\documentclass[12pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=16.4cm,textheight=22.5cm,centering]{geometry}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,booktabs,graphicx,tikz,xcolor,xurl,cite}
\usetikzlibrary{arrows.meta,calc,patterns,positioning}
\graphicspath{{figures/}}
\definecolor{phaseblue}{RGB}{37,80,119}
\definecolor{phasegreen}{RGB}{29,112,98}
\definecolor{phasegray}{RGB}{104,110,118}
\definecolor{renorm}{HTML}{19665F}
\definecolor{transverse}{HTML}{385B87}
\definecolor{softgray}{HTML}{818181}
\tikzset{>={Latex[length=2mm]}, every picture/.style={line cap=round,line join=round},
  figaxis/.style={draw=softgray!65,thin}, figlabel/.style={font=\small,align=center},
  figsmall/.style={font=\footnotesize,align=center}}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\providecommand{\fint}{\mathop{\mathchoice{\mkern3mu\rlap{\raisebox{.5ex}{\scriptsize$-$}}\mkern-3mu\int}{\mkern2mu\rlap{\raisebox{.35ex}{\tiny$-$}}\mkern-2mu\int}{\int}{\int}}\nolimits}
\allowdisplaybreaks[2]
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.3em,itemsep=.25em}

\title[Algebraic rigidity in the circle and divisor problems]{Algebraic Rigidity and Higher-Order Spacing in the Circle and Divisor Problems}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@gmail.com}
\date{December 2, 2026}
\subjclass[2020]{11P21, 11N37, 11L07, 42B20}
\keywords{Gauss circle problem, Dirichlet divisor problem, exponential sums, decoupling, Bombieri--Iwaniec method, first spacing, algebraic rigidity}
\begin{document}
\begin{abstract}
We study how higher-order frequency geometry and arithmetic rigidity can extend the Bombieri--Iwaniec method for Gauss's circle problem and Dirichlet's divisor problem. A third van der Corput transformation on the actual curvature window produces a cubic cone in four dimensions, parametrized by rational slopes. A twelfth-moment estimate and a determinant-one count of Farey pairs yield the exponent $34/109<5/16$. An eighth-moment argument exploiting a triple zero and multiscale integer-strip counting, combined with the complementary inverse-type spacing method of Cen, Gao, Zhang and Zhang, gives the stronger exponent $295/949$ for both problems. We also combine an earlier first-spacing refinement with their distributional large-sieve approach, extending the range of non-integral moment orders in which square-root cancellation holds.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}\label{circle:sec:intro}

Gauss's circle problem and Dirichlet's divisor problem are two of the oldest problems concerning the distribution of integers. Let
\begin{equation}\label{circle:eq:error}
 E(X)=\sum_{a^2+b^2\le X}1-\pi X,
\end{equation}
where the sum is over $(a,b)\in\mathbb Z^2$, and let
\begin{equation}\label{circle:eq:divisor-error}
 \Delta(X)=\sum_{1\le n\le X}d(n)-X\log X-(2\gamma-1)X.
\end{equation}
Here $d(n)=\sum_{a\mid n}1$ is the divisor function and $\gamma$ is Euler's constant. We seek estimates of the form
\[
 E(X)=O_\epsilon(X^{\theta+\epsilon})\qquad\text{and}\qquad
 \Delta(X)=O_\epsilon(X^{\theta+\epsilon}),
\]
with $\theta$ as small as possible. The variable $X$ in the circle problem is the square of the radius.

The elementary geometric argument of Gauss and the hyperbola method of Dirichlet give $\theta=1/2$. In the opposite direction, the work of Hardy and Landau established $1/4$ as a lower obstruction. In particular, Hardy's results \cite{HardyCircle,HardyDivisor,HardyDivisorLong,BKZ} give
\[
 E(X)=\Omega\bigl((X\log X)^{1/4}\bigr),\qquad
 \Delta(X)=\Omega\bigl((X\log X)^{1/4}\bigr).
\]
Here $f(X)=\Omega(g(X))$ means that $|f(X)|\ge c|g(X)|$ along an unbounded sequence for some $c>0$. The conjectures associated with Hardy predict that for every $\epsilon>0$,
\[
 E(X)=O_\epsilon(X^{1/4+\epsilon})
 \qquad\text{and}\qquad
 \Delta(X)=O_\epsilon(X^{1/4+\epsilon}).
\]
Despite considerable progress, the conjectural power $1/4$ has not been reached. Table~\ref{circle:tab:history} records principal stages of the upper-bound history (including some parallel developments, not exclusively strict records). For further historical details and references we refer the reader to the survey of Berndt, Kim and Zaharescu \cite{BKZ} and the tables in \cite{ExpDB,CGZZ}.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}llcc@{}}
\hline
Year & Work & Circle & Divisor\\\hline
1834; 1849 & Gauss; Dirichlet & $1/2$ & $1/2$\\
1903 & Vorono\"i & -- & $1/3$\\
1906 & Sierpi\'nski & $1/3$ & --\\
1912--13 & Landau & $1/3$ & --\\
1922--23 & van der Corput & $33/100$ & $33/100$\\
1924--25 & Littlewood--Walfisz, Landau; Hardy & $37/112$ & --\\
1927 & Walfisz & $163/494$ & --\\
1928 & Nieland; van der Corput & $27/82$ & $27/82$\\
1934 & Titchmarsh & $15/46$ & --\\
1942 & Hua & $13/40$ & --\\
1950--53 & Chih; Richert & -- & $15/46$\\
1962--63 & Yin (corrected by Chen); Chen & $12/37$ & --\\
1969 & Kolesnik & -- & $12/37$\\
1973 & Kolesnik & -- & $346/1067$\\
1982--84 & Kolesnik; Nowak & $35/108$ & $35/108$\\
1985 & Kolesnik & $139/429$ & $139/429$\\
1988 & Iwaniec--Mozzochi & $7/22$ & $7/22$\\
1993 & Huxley & $23/73$ & $23/73$\\
2003 & Huxley & $131/416$ & $131/416$\\
2023 & Li--Yang \cite{LY} & $\frac{3292+25\sqrt{1717}}{13762}$ & $\frac{3292+25\sqrt{1717}}{13762}$\\
2026 & Earlier first-spacing note \cite{Hu} & $573/1828$ & $573/1828$\\
Oct. 2026 & Cen--Gao--Zhang--Zhang \cite{CGZZ} & $209/670$ & $209/670$${}^{*}$\\
 & Present intermediate bound & $34/109$ & $34/109$\\
 & Present main bound & $295/949$ & $295/949$\\\hline
\end{tabular}
\caption{Selected historical upper bounds in squared-radius normalization for the circle problem and the usual normalization for the divisor problem. The recent entries include preprint bounds. The starred divisor entry is the consequence of the reciprocal-sum estimate in \cite[Theorem~1.2]{CGZZ}, rather than a separately stated divisor theorem there; see Section~\ref{circle:sec:overview}.}\label{circle:tab:history}
\end{table}

One of the earliest steps towards these estimates is itself an algebraic observation. The Dirichlet hyperbola method, applied to the involution $(a,b)\mapsto(b,a)$ of the lattice region $ab\le X$, gives
\[
 \sum_{n\le X}d(n)=2\sum_{a\le\sqrt X}\left\lfloor\frac Xa\right\rfloor-\lfloor\sqrt X\rfloor^2.
\]
The square is precisely the overlap of the two halves. On the circle side, the arithmetic identity
\[
 r_2(n)=4\sum_{d\mid n}\chi_4(d)
\]
plays a similar role; here $\chi_4$ is the nonprincipal character modulo four and $r_2(n)$ counts representations as a sum of two squares. Both identities give access to arithmetic information that is not readily available in a direct lattice-point count. Once an underlying algebraic structure has been found, one may try to exploit it to reduce the error term. This is the point of view we pursue below, now in the transformed exponential sums rather than in the original counting functions.

The Bombieri--Iwaniec method was introduced in \cite{BI} for the pointwise estimation of $|\zeta(1/2+it)|$. Iwaniec and Mozzochi \cite{IM} adapted the method to the circle and divisor problems; Huxley developed its arithmetic spacing theory in a series of works culminating in \cite{HuxleyIII}. The method dissects a long exponential sum by rational approximation to the local slope (a Farey dissection). After local transformations, the double large sieve reduces the estimation to two problems: the distribution of the transformed frequencies (first spacing), and the clustering of the points at which the resulting sums are sampled (second spacing). Huxley's resonance-curve analysis led to $\theta=131/416=0.3149038\ldots$ in 2003, which remained the established bound for twenty years. In his 1996 monograph \cite[p.~280]{Huxley}, he suggested $5/16$ as a possible limit of the method with the techniques then available.

A particularly important development for the method was the introduction of decoupling into exponential-sum estimates. In his work on the zeta function, Bourgain \cite{Bourgain} used decoupling to prove the bound $|\zeta(1/2+it)|\ll_\epsilon |t|^{13/84+\epsilon}$. Bourgain and Watt \cite{BW} subsequently used perturbed-cone estimates in their study of short-interval mean squares of the zeta function. In 2023, Li and Yang \cite{LY} combined the small-cap decoupling of Guth and Maldague \cite{GM} with Huxley's second-spacing theory, obtaining
\[
 E(X)=O_\epsilon(X^{\theta_{\rm LY}+\epsilon}),\qquad
 \Delta(X)=O_\epsilon(X^{\theta_{\rm LY}+\epsilon}),
 \qquad \theta_{\rm LY}=\frac{3292+25\sqrt{1717}}{13762}.
\]
Their work opened a new way to exploit the geometry of first spacing. In an earlier note \cite{Hu}, the author obtained $573/1828=0.3134573304\ldots$ by carrying the amplitude-dependent wave-envelope estimate through the first-spacing calculation more finely. This was a refinement of the machinery of Li and Yang, not a new arithmetic framework.
In particular, the first-spacing estimate in \cite{Hu} improves upon the
interpolation-based estimate of Li and Yang \cite[Lemma~3.7 and Proposition~3.1]{LY}.
At the non-integral moment order $q=9/2$ and the scale $\eta=(KL)^{-1}$,
their estimate gives $G_{9/2}\ll_\epsilon (KL)^{1/2+1/90+\epsilon}$
in the range $L^{11/7}\le K\le L^3$ (with $1\le L<K$), whereas
\cite{Hu} gives $G_{9/2}\ll_\epsilon (KL)^{1/2+\epsilon}$ in this range,
achieving the expected square-root cancellation.
This refinement may also be of independent interest, apart from its
application to the circle and divisor problems.
The question that remained was whether one could obtain genuinely new cancellation by finding additional algebraic structure.

In October 2026, Cen, Gao, Zhang and Zhang \cite{CGZZ} made a striking advance, obtaining $209/670=0.3119402985\ldots$ and thereby crossing the historical threshold $5/16$. To see where the new difficulty lies, let $T$ denote the main parameter, and consider the typical reciprocal exponential sum (with $e(z)=\exp(2\pi i z)$)
\[
 \sum_{h\sim H}\sum_{n\sim M}e\left(\frac{hT}{n}\right),
 \qquad \rho=\frac{HT}{M},\qquad p=\log_T\rho.
\]
The proof of \cite{CGZZ} is naturally divided into three ranges of $p$. In the small-oscillation range classical exponent pairs suffice. In the large-oscillation range they apply the Bombieri--Iwaniec method, keeping the fourth- and sixth-power contributions of a cone distribution estimate separate in the double large sieve.

The first-spacing refinements in \cite{Hu} and \cite[Section~6 and Appendix~B]{CGZZ}
are complementary. The former refines the decomposition of the local
square-function energy to reduce the loss arising from interpolation,
whereas the latter preserves distinct distributional contributions
through a modified double large sieve inequality. Section~\ref{circle:sec:split-distribution}
combines these two refinements by retaining the radial width in the
integer count and treating the radial contribution with its own amplitude
cutoff. This gives a further first-spacing estimate, without changing
the circle and divisor exponents established below.

The most distinctive ingredient of their proof occurs in the intermediate range. They first transform the long reciprocal sum into a sum with a square-root phase, and only then localize the dual variable. The high Taylor coefficients are proportional to
\[
 A_j(h,q)=\binom{1/2}{j}\sqrt{Th}\,q^{1/2-j}.
\]
The degree-five Vinogradov mean value theorem controls the appropriate moment on a fixed leading-coefficient fiber. What remains is to count pairs whose high Taylor coefficients are close at different resolutions. The explicit inversion of the coefficient relations cancels the first-order error in that count. This is a new inverse-type spacing argument: although it replaces the Farey dissection in the intermediate range, it retains the large-sieve principle of controlling a family of local sums by the distribution of their coefficients. The underlying idea is closely related to that of Bombieri and Iwaniec.

Modern decoupling makes it possible to revisit the original Farey-based approach itself. In this paper we develop that approach in two stages. The first is to obtain an estimate below $5/16$ using higher-order decoupling within the Farey dissection. The second is to find further algebraic relations in the transformed frequencies and exploit them in a mixed moment. For the stronger bound we also make use of the complementary inverse-type argument of \cite{CGZZ}.

After the first two van der Corput transformations, the full frequency vector is
\[
 (k\ell,\ell,\ell\sqrt k,\ell/\sqrt k).
\]
The last entry is usually incorporated into the coefficients when applying a three-dimensional cone estimate. The important question is not simply whether a four-dimensional cone estimate is available. We must first put the frequency geometry into a form in which its arithmetic structure can be used at the scales relevant to the large sieve.

Here the physical domain matters. On the actual sampling band, the curvature coordinate is positive and bounded away from zero on its natural scale. The next stationary-phase transformation is therefore uniformly nondegenerate. Temporarily disregarding the lower-order perturbation, the stationary value of $\ell(kv+2\sqrt{uk})-hk$ is
\[
 \frac{\ell u}{h/\ell-v}.
\]
A useful feature of this third transformation is that the new angular variable is a rational slope. With the perturbation restored, a scale-dependent change of variables leads to the frequency functions
\[
 \lambda\left(1,s,\frac{1}{s-c},\frac{1}{(s-c)^2}\right).
\]
After multiplication by $(s-c)^2$, the four functions form a basis of the cubic polynomials. The frequency surface is thus a linear image of the cubic moment-curve cone in $\mathbb R^4$. Crucially, two of its coordinates still correspond to exact integer Fourier characters. The cubic-cone estimates of Ko--Lee--Oh \cite{KLO} and Gan--Maldague--Oh \cite{GMO} allow us to combine this geometry with the arithmetic of the rational slopes.

We first use the elementary fact that distinct reduced rational slopes have a nonzero integer determinant. At sufficiently fine angular resolution the twelfth moment separates these directions, and repeated frequencies on one generator can be treated by orthogonality. On the sampling side, the reciprocal phase supplies a determinant-one relation between pairs of Farey fractions. The resulting second-spacing estimate permits the longer local length $N\asymp M\rho^{-2/5}$. Together these two observations yield the following bound.

\begin{theorem}\label{circle:thm:barrier}
For every $\epsilon>0$ and every real $X\ge4$,
\[
 E(X)=O_\epsilon(X^{34/109+\epsilon})
 \qquad\text{and}\qquad
 \Delta(X)=O_\epsilon(X^{34/109+\epsilon}),
\]
where $34/109=0.3119266055\ldots$.
\end{theorem}

The proof uses classical exponent pairs, the new twelfth-moment and second-spacing estimates, and the distribution estimate of \cite[Sections~5--6]{CGZZ} in the larger-oscillation range. In particular, the Farey-based estimates cover the intermediate range without invoking the coefficient inversion of \cite[Sections~3--4]{CGZZ}. The role of higher-order decoupling in this first step is to make an arithmetic separation property effective at the required resolution.

There is, however, a further difficulty. At coarser relative resolution, several rational directions can lie in a single cap. Separation alone no longer provides enough information. We then use the four-dimensional frequency space differently. In the mixed eighth moment, the four additive constraints allow a test function with a triple zero at the center of one angular interval:
\[
 F_v(s)=\frac{(s-v)^3}{(s-c)^2}.
\]
By putting two endpoints in one interval and six in the other, we can suppress the latter group's contribution to third order and constrain the difference of the former two integer frequencies. The additional cancellation in the resulting strip slope is especially useful: to the required precision the slope is independent of the physical cell in which we froze the moving phase. The detailed argument in Section~\ref{circle:sec:eight} shows how this independence permits an averaged integer count, followed by a three-scale recursion for the near interactions.

We can now use the extra algebraic information also in the range where the twelfth-moment separation argument is insufficient. Combining the strengthened eighth moment with the other spacing estimates leads to our main result.

\begin{theorem}\label{circle:thm:circle}
For every $\epsilon>0$ and every real $X\ge4$,
\[
 E(X)=O_\epsilon(X^{295/949+\epsilon})
 \qquad\text{and}\qquad
 \Delta(X)=O_\epsilon(X^{295/949+\epsilon}),
\]
where $295/949=0.3108535300\ldots$.
\end{theorem}

The difference between the two stages is worth emphasizing. At fine resolution the arithmetic separates distinct directions; when the directions are unresolved, we instead constrain the additive relations between them. In both cases it is the special algebraic structure of the frequency set, rather than the moment order alone, that reduces the possible resonances.

A related algebraic perspective is the work of Jing and Wu \cite{JW}, which gives near-diagonal additive-energy bounds for finite sets on real algebraic surfaces in $\mathbb R^3$ under appropriate nonconcentration hypotheses. To our knowledge, an algebraic counterpart of the mixed cubic-cone estimates of \cite{GMO}, at the anisotropic resolutions and with the radial multiplicities needed here, is not presently available. Such a formulation would be very useful: it could make the proof of the higher-order spacing estimate considerably more transparent. We hope to return to this formulation in subsequent work if the necessary algebraic estimate can be established.

\medskip\noindent\textbf{Organization.}
Section~\ref{circle:sec:overview} introduces notation and reduces the two discrepancy estimates to a common family of reciprocal sums. Section~\ref{circle:sec:sampling} sets up sampling on the Farey arcs. Section~\ref{circle:sec:transfer} performs the third transformation and proves the finite-window normal form, explaining how to pass from a moving reciprocal phase to a fixed cubic cone without losing the two integer Fourier conditions. Sections~\ref{circle:sec:local} and \ref{circle:sec:secondspacing} give the twelfth moment and the new Farey-pair count, respectively; Section~\ref{circle:sec:barrierproof} uses these to prove Theorem~\ref{circle:thm:barrier}. The reader interested in this first bound need not read the mixed-product part of Section~\ref{circle:sec:transfer} or Section~\ref{circle:sec:eight}. The latter section contains the main additional argument of the paper: Hermite interpolation, a triple-zero test, an averaged strip count and the multiscale recursion. Section~\ref{circle:sec:global} combines these estimates with the complementary estimates of \cite{CGZZ} to prove Theorem~\ref{circle:thm:circle}. Section~\ref{circle:sec:outlook} discusses the possibility of iterating the algebraic mechanism. Section~\ref{circle:sec:split-distribution} gives a separate refinement of the quadratic-cone first-spacing estimate and may be read independently of the proofs of the two discrepancy bounds.

\medskip\noindent\textbf{Acknowledgments.}
The author is grateful to Xiaochun Li for his
suggestions on earlier drafts of this work, for
pointing out that an early version had not yet pushed
the exponent below $5/16=0.3125$, and for encouraging
the author to pursue further improvements. The author
also thanks him for drawing attention to the work of
Jing and Wu~\cite{JW} on additive energy on algebraic
surfaces, which was helpful in the preparation of
an earlier version of this manuscript.

The author also thanks Junyong Zhang for his
suggestions and encouragement, and Xuerui Yang for his helpful comments
on the earlier preprint~\cite{Hu}, in particular for drawing attention
to the square-root cancellation at non-integral moment orders.

\medskip\noindent\textbf{AI statement.}
The author began exploring possible improvements
to the 2023 work of Li and Yang~\cite{LY} with AI
in July 2026, initially using GPT-5.6 and
subsequently GPT-6. The earlier first-spacing
refinement~\cite{Hu} was obtained in late August
2026, shortly after the release of GPT-6.
That result should be regarded as a refinement
of the work of Li and Yang, whose analytic
framework it follows.

In mid-November 2026, building on the earlier
first-spacing refinement and the recent work of
Cen, Gao, Zhang and Zhang~\cite{CGZZ}, the author
revisited the problem using a multi-agent system
combining GPT-6.2 and Tencent's Hunyuan 4 models.

In the initial rounds, the author supplied several mathematical
leads. The first prompt asked the agent system to identify the
limiting exponent of the method of Cen et al. and to improve on
$209/670$, drawing on the short-interval Weyl-sum estimates
in~\cite{HuWeyl} and the arithmetic-complexity arguments in the
joint work of Hu and Jing on the Lonely Runner Conjecture~\cite{HuJing2026},
in particular the Green--Walker argument for extracting a structured
subset contained in an arithmetic box.
The motivation for these suggestions was the principle of accepting a
controlled loss of mass in exchange for a simpler arithmetic description
of the remaining object, as illustrated by the compression of GCD graphs
in the work of Koukoulopoulos and Maynard~\cite{KM2020} and the related
work of Green and Walker~\cite{GW2021}. In a broader sense, the classical
Dirichlet hyperbola method is an elementary illustration of how an exact
symmetry can simplify the representation of a counting problem. The
hope was that the symmetry of the circle problem might likewise be
reflected in further algebraic rigidity or low-complexity representations,
and that this structure could be converted into additional cancellation
through Fourier-analytic arguments, ultimately improving the error term.

The author conducted three rounds of exploration in total.
The first two rounds took approximately
twelve hours altogether and yielded only very small improvements over
the bound of Cen et al., without producing a new method.

In the final round, the author provided no mathematical hints or
restrictions on the approach, allowing up to twenty Hunyuan 4
subagents to work in parallel and to use any mathematical method.
This run lasted approximately three hours. The main higher-order spacing argument presented
in this paper was generated directly by the AI agent system in this run.
Although the resulting argument does not directly use the GCD-graph
methods, its use of algebraic rigidity to improve spacing estimates
shares something of the motivation described above.
The separate distributional refinement in Section~\ref{circle:sec:split-distribution}
was subsequently developed with AI assistance at the author's suggestion
to compare and combine the earlier first-spacing estimate with the
approach of Cen et al.

AI tools also assisted with parameter calculations
and the preparation and revision of the manuscript.
Responsibility for the mathematical claims and
their verification remains with the author.

\section{Notation and reduction to reciprocal sums}\label{circle:sec:overview}
We collect some conventions used throughout the proof. Write $e(u)=\exp(2\pi i u)$, $\psi(u)=u-\lfloor u\rfloor-1/2$ and $\|u\|_{\mathbb R/\mathbb Z}=\min_{j\in\mathbb Z}|u-j|$. The notation $A\ll B$ means $|A|\le CB$ for a constant independent of the large parameters; a subscript indicates permitted dependence. We write $A\asymp B$ when $A\ll B\ll A$ for positive quantities, and $n\sim M$ for an integer in a dyadic interval of scale $M$. The parameter $\epsilon>0$ may be arbitrarily small, and fixed powers of logarithms are absorbed into $T^\epsilon$. We use $\mathbb T=\mathbb R/\mathbb Z$, and $\fint$ for an integral divided by the measure of its domain. Norms with subscript $\#$ use normalized measures. Unless stated otherwise the implicit constants may depend on fixed comparison constants in the dyadic ranges. The parameters of the Farey dissection and the subsequent changes of coordinates are defined where they first enter. In particular, $p$ always denotes the logarithmic oscillation scale in the original reciprocal sum.

The classical circle reduction, in the form of \cite[Proposition~2.1 and (2.1)]{CGZZ}, reduces the error to dyadic sums of $\psi(f(n))$ with $T=X$, $M\le\sqrt T$, $I\subset[M,2M]$ and one of the phases
\[
 f(n)=\frac{T}{4n+1},\quad\frac{T}{4n-1},\quad
       \frac{T}{4n}+\frac14,\quad\frac{T}{4n}-\frac14 .
\]
For the divisor error the exact hyperbola identity displayed in Section~\ref{circle:sec:intro}, followed by the elementary harmonic-sum expansion, gives
\begin{equation}\label{circle:eq:divisorreduction}
 \Delta(X)=-2\sum_{1\le n\le\sqrt X}\psi(X/n)+O(1).
\end{equation}
We use the same dyadic decomposition with $T=4X$ and $f(n)=T/(4n)$, so again $M\le\sqrt T$. Thus both reductions lead to the family
\[
 f(n)=\frac{T}{4(n+M\alpha)}+\frac{T\kappa}{M},\qquad
 M\alpha\in\{0,1/4,-1/4\},
\]
where the constant term is $0$ or $\pm1/4$. All subsequent phase derivatives, Farey counts and first-spacing arguments apply to this family, including $\alpha=\kappa=0$.
The quantity to estimate, uniformly for \(H\le H'\le2H\), is
\begin{equation}\label{circle:eq:reciprocal}
 \frac{|S|}{H},\qquad
 S=\sum_{H\le h<H'}\ \sum_{n\in I\cap\mathbb Z}e(hf(n)).
\end{equation}
Indeed, for either target exponent \(\beta\in\{34/109,295/949\}\), blocks with \(M<2T^\beta\) contribute \(O(T^\beta)\) to the sawtooth reduction by summing their lengths. Otherwise the standard upper and lower trigonometric approximants to the sawtooth, with cutoff \(\lfloor MT^{-\beta}\rfloor\), have constant-term cost \(O(T^\beta)\) and leaves dyadic \(H\le MT^{-\beta}\). Logarithmic losses from these subdivisions are absorbed into \(T^\epsilon\). Right continuity recovers integral \(X\) from nonintegral \(X\). Write \(\rho=HT/M=T^p\) and \(M=T^m\). All normalized integrals below use probability measure on the indicated domains. Fixed multiplicative changes in dyadic parameters have no effect on the exponents.

Divide the \(n\)-interval at length \(N\) and group the resulting Farey arcs by denominator \(Q\). Two applications of the van der Corput transformation give sums in integers \(k\asymp K,\ell\asymp L\). Each arc selects a point at which such a sum is evaluated. Counting nearby sample points gives a factor involving the second spacing, while the size distribution of the sum on a physical box gives the first spacing. An improvement in either factor is useful only for lengths for which the other is still under control. The sampling inequality \eqref{circle:eq:sampling} keeps these two costs explicit.

To see the origin of the new first spacing, consider the phase \(\ell(kv+2\sqrt{uk})\), with \(u>0\). At a stationary point for the dual integer \(h\) one has \(\sqrt{u/k}=h/\ell-v\). Subtracting \(hk\) gives \(\ell u/(h/\ell-v)\). The perturbation in the true phase supplies a second horizontal character, while \(h\) and \(\ell\) remain integers. After scaling, the relevant four coordinates of a frequency on a small vertical window span
\[
 \lambda\bigl(1,s,(s-c)^{-1},(s-c)^{-2}\bigr),
 \qquad \lambda=\ell/L .
\]
Here \(s\) is a rescaled slope \(h/\ell\), and \(c\) is the center of the window. Multiplication by \((s-c)^2\) turns the four coordinate functions into a basis of the cubics. The cubic cone estimates of \cite{KLO,GMO} are applicable. The two horizontal variables still integrate exactly over a torus. This last fact distinguishes integer conditions from the approximate conditions afforded by the finite vertical window.

For the first theorem it suffices to use the square-sum estimate at $L^{12}$: if $Y\gg W^6$ by a power, the final angular caps are finer than the separation of distinct rational rays. Together with the two-coordinate Farey count, the length $N\asymp M\rho^{-2/5}$ makes this regime available. The resulting bound $T^{5/12-p/6+\epsilon}$ meets the classical exponent-pair bound $T^{(13p+3/2)/31+\epsilon}$ at $p=137/218$. Section~\ref{circle:sec:barrierproof} verifies all size conditions and covers the larger range using the known three-dimensional distribution estimate. This proof needs no mixed eighth moment.

Consider two angular intervals, each of width \(\delta\), at distance \(k_*\delta\) from one another. In this paragraph \(k_*\) denotes their separation in units of their width. Splitting the mixed eighth moment into two factors of degrees two and six leaves only two points on the first interval. If the center of the second is \(s_J\), test the frequency difference against
\[
                 \frac{(s-s_J)^3}{(s-c)^2}.
\]
All six terms there are \(O(\delta^3)\). On the first interval the derivative has size \((k_*\delta)^2\). The difference between its two endpoints therefore gives a narrow strip for their integer differences. Its width contains a term proportional to \(\delta/k_*^2\), where a first-order estimate would give \(\delta/k_*\). The center of the strip can be replaced, with a quantified error, by a point independent of \(c\). We can now average the count over an equally spaced grid. For nearby intervals this test gives little. Positivity instead bounds their contribution by the eighth moment on one finer interval, where the procedure can be repeated. Balancing the cost of the two ranges at three consecutive scales gives \(9/16\) in \eqref{circle:eq:static-eight}.

Finally the new first spacing allows an interval length \(N\asymp M\rho^{-2/5}\) in the range governing the exponent. At that length we use the determinant-one relation between two Farey approximants to bound their simultaneous proximity in reciprocal and curvature coordinates. Here the improved eighth moment gives \(T^{59p/128+\epsilon}\) at the right end of its useful range. The older distribution estimate gives \(T^{(10-p)/30+\epsilon}\) on the other side. Their intersection is \(p=640/949\). The full argument must check that shorter \(M\), other denominators and the middle range never give a larger exponent. For the stronger theorem this is done in Section~\ref{circle:sec:global}.

\section{Sampling on the Farey arcs}\label{circle:sec:sampling}
We return to the double sum on an individual arc before completing its two
interval restrictions. This order preserves the smoothness of its summand
in the variable to which the next van der Corput transformation will be applied.

Throughout this section \(R^2\asymp M^3/(NT)\),
\(R\le Q\le c_*H\), \(R<H<N<M\), and
\[
 \begin{gathered}
 H/R^2+HN^2/(MR^2)\ll1,\qquad t=Q/R,\quad W=H/R,\quad d_0=t^{-2},\\
 K\asymp Nt/R,\qquad L\asymp Wt,\qquad Y=NH/R^2.
 \end{gathered}
\]
We take \(K,L\) dyadic and \(Y\) tending to infinity.
The horizontal coordinates are taken modulo one. Let
\(\gamma_I,b_I,\kappa_I,a_I/d_I\) be the parameters in
\cite[(5.7)--(5.9)]{CGZZ}, put
\[
 x_I=(\bar a_I/d_I,\bar a_I b_I/d_I,t_I,-\kappa_I t_I/2),
 \quad t_I=(\gamma_Id_I^3)^{-1/2},\qquad
 y_{k\ell}=(k\ell,\ell,\ell\sqrt k,\ell/\sqrt k).
\]
In particular \(t_I\asymp d_0\sqrt K\). Denote by \(n_Q\) the number
of arcs with \(d_I\asymp Q\), counted with multiplicity, and by \(B_Q\)
the four-coordinate pair count in \cite[(5.9)]{CGZZ}. For intervals
\(J_1,J_2,J_3\), let \(E_J\) consist of \(k\asymp K,\ell\asymp L\)
with \(k\in J_1,\ell\in J_2,\ell/\sqrt k\in J_3\). Put
\[
 \begin{gathered}
 E=(KL,L,L\sqrt K,L/\sqrt K),\qquad
 b_\mu(k,\ell)=\prod_{i=1}^4(y_{k\ell,i}/E_i)^{\mu_i},
 \\
 F_\mu^*(x)=\sup_J\Big|\sum_{(k,\ell)\in E_J}b_\mu(k,\ell)
 e(x\cdot y_{k\ell})\Big|,\qquad \mu\in\{0,1\}^4.
 \end{gathered}
\]
The norm \(\|\cdot\|_{q,\#}\) here uses probability measure on two
horizontal circles and the rectangular region
\(x_3\asymp d_0\sqrt K,\ |x_4|\le C d_0\sqrt K\).
The comparison constants in the third coordinate are fixed positive
numbers chosen to include all the arcs.
The strict positivity of the third coordinate is essential here. Replacing
this region by the full centered box introduces points where the curvature
of the next phase degenerates.

The error from long arcs, large denominators, and the first two
transformations is \(O_\epsilon(T^\epsilon M\sqrt{H/N})\) in the
unnormalized sum, by the proof of \cite[(5.14),(5.17)]{CGZZ}.
In that proof the Taylor error preceding the two transformations has bounded
mixed variation by \(H/R^2+HN^2/(MR^2)\ll1\).
In (5.17) the stationary coordinates satisfy
\[
 x_*^2=(k-\kappa_I)/(\gamma_Id_I),\qquad
 h_*=\ell/(2\sqrt{\gamma_Id_I(k-\kappa_I)}).
\]
Each belongs to a prescribed interval. For fixed \(\ell\) they give one interval in
\(k-\kappa_I\). Replacing this by the same interval in \(k\) changes at
most two terms, of total size \(O(LR^2/Q)=O(H)\) per arc.
The sum of these errors is \(O(MH/N)\), since \(n_Q\ll(M/N)t^{-2}\).
After factoring out \(R^2/Q\), the amplitude, including the residual
phase
\[
 t_I\ell\big(\sqrt{k-\kappa_I}-\sqrt k+\kappa_I/(2\sqrt k)\big),
\]
has mixed derivatives of orders \(i,j\in\{0,1\}\) bounded by
\(O(K^{-i}L^{-j})\), by the estimates following (5.17).
Two applications of partial summation therefore express it by rectangular
prefixes whose coefficients have bounded total variation. Their intersections
with the stationary restrictions are precisely of the form \(E_J\).
Consequently the contribution of this denominator block, apart from the
errors just recorded, is at most a constant times
\((R^2/Q)\sum_I F_0^*(x_I)\), summed over \(O(1)\) rectangles.

Divide the physical box into \(P\asymp H^4N^2Q^2/R^8\) equal cells
of side lengths comparable to \(1/E_i\). We may take each side a small
fixed multiple of \(1/E_i\). For the cell multiplicities \(n_C\) one
has \(\sum n_C=n_Q\) and \(\sum n_C^2\ll B_Q\). Indeed the relative
distance of two \(t_I\)'s is \(O((d_0KL)^{-1})=O(1/Y)\), and the
distance of the corresponding \(\kappa_I\)'s is
\(O((d_0L)^{-1}+Y^{-1})=O(Q/H)\). The two horizontal conditions are
exactly those at resolutions \(1/(KL)\) and \(1/L\).
A product of four one-dimensional fundamental-theorem-of-calculus bounds
majorizes the supremum on \(C\), for fixed \(J\), by
\(O(\sum_\mu\fint_C F_\mu^*)\). Taking the supremum over \(J\)
preserves this bound. H\"older on cells and interpolation between
\(\ell^1,\ell^2\) for \(n_C\) give, for \(q\ge2\),
\begin{equation}\label{circle:eq:sampling}
 \sum_I F_0^*(x_I)\ll P^{1/q} n_Q^{\,1-2/q} B_Q^{1/q}
       \sum_\mu\|F_\mu^*\|_{q,\#}.
\end{equation}

\section{The third transformation and the physical window}\label{circle:sec:transfer}

\subsection{The stationary phase and exact integer characters}
Set \(v=x_1,\alpha=x_2,\ x_3=2\sqrt u,\ x_4=\omega\sqrt u\).
The longitudinal Jacobian is one, \(u\asymp Kd_0^2\), and
\(|\omega|\ll1\). At fixed \(\ell,J\) the sum over \(k\) runs over
one interval. Its phase is
\[
 \Phi(k)=\ell(kv+2\sqrt{uk}+\omega\sqrt{u/k}).
\]
The second derivative is negative and of size \(Ld_0/K\), and the
\(j\)-th derivative is \(O_j(Ld_0K^{1-j})\) for \(j\ge2\).
The scale parameter is \(KLd_0\asymp Y\); the normalized monomial
amplitude and its derivatives of any fixed order are bounded.
The interval form of \cite[Lemma 5.5.3]{Huxley} gives the sum over
integers \(h\) in the derivative range with its stationary amplitudes,
with error \(O((K/(Ld_0))^{1/2}+\log(2+L))\) per \(\ell\).
The constant stationary-phase factor is absorbed in the amplitude.

It is useful to see why this transformation is effective before treating the perturbation. If $\omega=0$, stationarity is the equation
\[
 \frac{h}{\ell}=v+\sqrt{u/k_0},\qquad k_0=\frac{u}{(h/\ell-v)^2}.
\]
In particular, the derivative range is a short interval of slopes of size comparable to $d_0$ after subtracting $v$. The intercept of the tangent line at $k_0$ is $u/(h/\ell-v)$. This is the new reciprocal phase, multiplied by $\ell$. Notice the change of arithmetic variables: $k$ is replaced by an integer $h$ while $\ell$ is unchanged. The angular parameter therefore comes from the pair $(\ell,h)$, and not from an arbitrary real point of a cubic cone. Figure~\ref{circle:fig:third-transform} illustrates the unperturbed transformation.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
  \begin{scope}
   \draw[->,phasegray] (0,0)--(5.05,0) node[right] {$k$};
   \draw[->,phasegray] (0,0)--(0,3.65) node[above] {$2\sqrt{uk}$};
   \draw[phaseblue,thick,domain=0.15:4.7,samples=80] plot (\x,{1.42*sqrt(\x)});
   \draw[phasegreen,thick] (0,1.065)--(4.72,3.299);
   \draw[densely dashed,phasegray] (2.25,0) node[below] {$k_0$} -- (2.25,2.13);
   \fill[phaseblue] (2.25,2.13) circle(1.8pt);
   \fill[phasegreen] (0,1.065) circle(1.5pt);
   \node[anchor=west,phasegreen] at (0.15,0.85) {$u/d$};
   \node[anchor=west,phasegreen] at (2.65,3.05) {slope $d$};
   \node[anchor=west,phaseblue] at (3.0,1.7) {phase};
   \node at (2.5,-0.72) {(a) Tangent intercept};
  \end{scope}
  \draw[->,thick,phasegray] (5.55,1.65)--(6.45,1.65) node[midway,above] {$B$};
  \begin{scope}[shift={(7.05,0.08)}]
    \draw[->,phasegray] (0,0)--(5.0,0) node[right] {$\ell$};
    \draw[->,phasegray] (0,0)--(0,3.4) node[above] {$h$};
    \fill[phaseblue!8] (0,0)--(4.6,1.15)--(4.6,3.25)--cycle;
    \draw[phasegray,densely dashed] (0,0)--(4.6,1.15) (0,0)--(4.6,3.25);
    \foreach \x in {1,...,4}{\foreach \y in {1,...,3}{\fill[phasegray!45] (\x,0.7*\y) circle(0.85pt);}}
    \draw[phasegreen,thick] (0,0)--(4.6,1.61);
    \draw[phaseblue,thick] (0,0)--(4.6,3.22);
    \foreach \x/\y in {2/0.7,4/1.4}{\fill[phasegreen] (\x,\y) circle(2pt);}
    \foreach \x/\y in {1/0.7,2/1.4,3/2.1,4/2.8}{\fill[phaseblue] (\x,\y) circle(2pt);}
    \node[anchor=west] at (0.65,3.45) {$d=h/\ell-v\asymp d_0$};
    \node[anchor=west,phasegreen] at (2.8,0.64) {one ray};
    \node at (2.45,-0.8) {(b) Dual integer pairs};
  \end{scope}
\end{tikzpicture}
\caption{Schematic of the third transformation. In (a) the horizontal linear term $kv$ has been subtracted: $d=h/\ell-v$ and the tangent intercept of $2\sqrt{uk}$ is $u/d$. In (b) the dual integer pairs lie in a sector of rational slopes; multiples of a primitive pair lie on the same ray. The coordinate scales are schematic.}\label{circle:fig:third-transform}
\end{figure}

We now return to the perturbation, retaining it because it is responsible for the second exact horizontal character.

Put \(d=h/\ell-v\), \(k_0=u/d^2\). At the stationary point
\(d=\sqrt{u/k_*}(1-\omega/(2k_*))\), so \(d\asymp d_0\).
Writing \(a=\omega/k_0\) gives \(k_*=k_0 z(a)^2\), where
\(z^3-z^2=-a/2\) and \(z(0)=1\). This analytic root supplies the exact
stationary phase
\[
 \Phi(k_*)-hk_*=\ell u/d+\ell\omega d+
 \ell\omega^2d^3G(a)/u,\qquad
 G(a)=\{2z-z^2+a/z-1-a\}/a^2 .
\]
For completeness, the equation for $z$ follows by substituting $k_*=k_0z^2$ into the stationary equation, which gives $1=z^{-1}-(a/2)z^{-3}$. Since the derivative of $z^3-z^2$ at $z=1$ equals $1$, the implicit function theorem gives a smooth analytic branch for $|a|\ll K^{-1}$. The stationary value, divided by $\ell u/d$, is $2z-z^2+a/z$. Its constant and linear terms in $a$ are $1+a$. This proves that the singularity defining $G$ at zero is removable, and also explains why the next term is quadratic in the perturbation. In particular, the linear term $\ell\omega d=h\omega-\ell\omega v$ is an exact integer character in $h$ after a shear of the other horizontal variable. The final term and all its fixed
derivatives in \(\ell/L,d/d_0\) are \(O_j(Ld_0/K)\). The stationary
amplitude divided by \(t\sqrt{K/L}\) has bounded derivatives in these
same variables. Replacing \(k_*\) by \(k_0\) in the endpoints of the
interval costs \(O(1)\) dual terms per \(\ell\), since \(k_*-k_0=O(1)\)
and \(Ld_0/K\ll1\). Thus all endpoint and transformation errors summed
over \(\ell\) are \(O_\epsilon(T^\epsilon t\sqrt{KL})\).
The three resulting cutoffs are intervals in
\(\ell,h/\ell,h-v\ell\), respectively: \(k_0\in J_1\) translates into
an interval in \(h/\ell\), while \(\ell/\sqrt{k_0}\in J_3\) translates
into one in \(h-v\ell\).

Partition \(v\) into intervals of length a small fixed multiple of \(d_0\),
with centers \(\bar v\). Set
\[
 s=(h/\ell-\bar v)/d_0,\qquad V=(v-\bar v)/d_0,\qquad
 \lambda=\ell/L,\qquad U=Lu/d_0 .
\]
Here \(U\asymp Y\). Subdivide the bounded \(s\)-range a fixed number of
times so that \(s-V\asymp1\) throughout each product region that meets
the stationary range. This follows from the positive lower bound on
\(d/d_0\), on choosing the physical \(V\)-interval sufficiently short.
The derivatives just obtained allow the smooth amplitude, including
the exact residual exponential, to be expanded in a Fourier series in
\((\lambda,s)\) on a fixed larger rectangle. Its coefficients have
an absolutely summable majorant uniform in \(u,v,\omega\), by integration
by parts after a smooth extension. The nonconstant phase left is
\(\ell(\alpha-\omega v)+h\omega+\lambda U/(s-V)\).

For clarity we justify uniformity in the moving endpoints. On the finite
set of frequencies in this macro interval let \(r(\ell,h)\) denote the
rank of \(h/\ell\), assigning equal ranks to ties. The ordering of
\(h-v\ell\) changes only at fractions
\((h-h')/(\ell-\ell')\) with denominator \(O(L)\). If \(v\) is such
a fraction take \(a/b=v\) in lowest terms; between successive fractions
use their mediant, adjoining fixed integer endpoints to the domain.
Then \(b\ll L,\ |a|\ll L\), and \(bh-a\ell\) has precisely the same
weak order as \(h-v\ell\). For a common modulus \(P_*\ll T^C\)
larger than twice the span of each integer label, all three cutoffs are
cyclic intervals in \(\ell,r(\ell,h),bh-a\ell\bmod P_*\).
The \(j\)-th coefficient of a normalized interval Fourier expansion
is bounded by \(C/(1+\min(j,P_*-j))\), by the geometric series.
Insert all three expansions, bound their coefficients by these common
majorants, and only then take the supremum over endpoints. Each resulting
sum has fixed frequency weights, apart from the horizontal translation
\[
 (\alpha,\omega)\longmapsto
 (\alpha-\omega v+(j_1-j_3a)/P_*,\ \omega+j_3b/P_*).
\]
For fixed \(u,v,\omega\) the first translation preserves horizontal
Haar measure in \(\alpha\). The second moves a bounded interval in
\(\omega\), which is covered with bounded multiplicity by full periods.
Minkowski's inequality therefore gives, with
\(S_c=\sum c_{\ell h}e(\ell\alpha+h\omega+\lambda U/(s-V))\),
\begin{equation}\label{circle:eq:static-reduction}
 \frac{\|F_\mu^*\|_{q,\#}}{\sqrt{KL}}
 \ll_\epsilon T^\epsilon\left(t+
       W^{-1}\sup_{\bar v,\,|c_{\ell h}|\le1}\|S_c\|_{q,\#}\right).
\end{equation}
The last norm uses two full horizontal circles, \(U\asymp Y\) and a
\(V\)-interval of bounded length, with normalized measure.
One sums the original macro intervals with their relative measures.
The coefficients in each norm are fixed throughout that whole interval.
The factor \(W^{-1}\) is \(t\sqrt{K/L}/\sqrt{KL}\asymp t/L\).

\subsection{Freezing the moving reciprocal phase}\label{circle:sec:freeze}

There is a difficulty which must be dealt with before applying decoupling. The phase $\lambda U/(s-V)$ is not an extension phase on a fixed frequency surface: the frequency variable $s$ and the physical variable $V$ occur in the same denominator. Freezing $V$ by simply replacing it by its center would require a very small physical window. This would reduce the resolution of the subsequent Fourier estimate. Instead, we change the longitudinal coordinates so that a whole family of nearby phases is represented by the same four frequency functions, up to an error whose derivatives are controlled. The two integer characters must remain exact throughout this operation.

Let $|s-S|\ll D$ be a parent angular interval. Partition the $V$-interval into cells of width $b\le Y^{-\kappa}$ and the $U$-interval into cells of length $H_A$, where
\[
 Yb\le H_A=Y^{1-\kappa},\qquad Yb^2D^4\ll1.
\]
The reason for the second condition will emerge from an exact identity below. Write $c$ for the center of a $V$-cell, $z=S-c$ and $v'=V-c$. The macrointerval construction ensures that $s-V$ and $s-c$ are uniformly bounded away from zero and are of bounded size.

\medskip\noindent\emph{Choice of the new coordinates.}
We look for a rational approximation in the four-dimensional space
\[
 \mathcal V_c=\operatorname{span}\{1,s,(s-c)^{-1},(s-c)^{-2}\}
\]
which matches $U/(s-V)$ to order three at $s=S$. The two affine degrees of freedom can absorb the value and first derivative, so first choose $A,B$ by matching the second and third derivatives. These two equations are
\[
 \frac{2A}{z^3}+\frac{6B}{z^4}=\frac{2U}{(z-v')^3},
 \qquad
 -\frac{6A}{z^4}-\frac{24B}{z^5}=-\frac{6U}{(z-v')^4}.
\]
The determinant is nonzero since $z\ne0$. Solving gives
\[
 A=\frac{Uz^3(z-4v')}{(z-v')^4},\qquad
 B=\frac{Uv'z^4}{(z-v')^4}.
\]
Put $g(s)=U/(s-V)-A/(s-c)-B/(s-c)^2$ and define the affine polynomial $P_1(s)=g(S)+g'(S)(s-S)$. Thus $g-P_1$ and its first three derivatives vanish at $S$. More is true: the remainder is exactly
\begin{equation}\label{circle:eq:freeze-identity}
 \frac{U}{s-V}-P_1(s)-\frac A{s-c}-\frac B{(s-c)^2}
   =\frac{U(v')^2(s-S)^4}{(z-v')^4(s-V)(s-c)^2}.
\end{equation}
To verify the identity, multiply the difference on the left by $(s-V)(s-c)^2$. The result is a polynomial of degree at most four, with a fourth-order zero at $S$. It is therefore a constant multiple of $(s-S)^4$. Evaluating at $s=V$ determines that constant to be $U(v')^2/(z-v')^4$; the case $V=c$ follows by continuity.

The simultaneous powers $(v')^2$ and $(s-S)^4$ in \eqref{circle:eq:freeze-identity} are decisive. A generic Taylor estimate in the angular variable would supply the fourth power alone. Here the change of coordinates also absorbs the term linear in the motion of the physical pole. As a result the residual phase is bounded by $O(Yb^2D^4)$, not $O(YD^4)$.

\medskip\noindent\emph{Preservation of the integer conditions.}
Set $r=(s-S)/D$. On the normalized cap, multiplication of the remainder in \eqref{circle:eq:freeze-identity} by $\lambda$ gives a smooth symbol with every fixed number of derivatives in $(\lambda,r)$ bounded by $O_j(Yb^2D^4)$. This follows directly by differentiating the displayed identity: the denominators are separated from zero and each angular derivative in $r$ carries the factor $D$. The assumed scale condition makes these bounds uniform. After a fixed smooth extension, the residual exponential has a Fourier series in $(\lambda,r)$ with a common absolutely summable majorant for its coefficients. It can consequently be removed at the price of fixed frequency modulations and a bounded norm factor.

The affine phase is harmless for a different reason. Write $P_1(s)=a_0+a_1s$. Since $\lambda=\ell/L$ and $s=(h/\ell-\bar v)/d_0$, we have the exact identity
\[
 \lambda P_1(s)=\frac{a_0-a_1\bar v/d_0}{L}\,\ell
              +\frac{a_1}{Ld_0}\,h.
\]
It translates the two horizontal variables, preserving their Haar measure. No approximation to $\ell$ or $h$ has been made; in a moment expansion the corresponding two signed integer sums are still exactly zero.

\medskip\noindent\emph{The fixed cone and its resolution.}
The resulting four frequency coordinates are
\[
 \lambda(1,s,(s-c)^{-1},(s-c)^{-2})
  =\frac{\lambda}{(s-c)^2}\big((s-c)^2,s(s-c)^2,s-c,1\big).
\]
The entries in parentheses form a basis of the cubic polynomials in $s$, with uniformly bounded change-of-basis matrices on the macrointervals. The radial factor $\lambda/(s-c)^2$ is positive and comparable to one. Thus, after a linear change, the frozen surface is the cone over the cubic moment curve. The horizontal variables in these frequency coordinates are $L(\alpha+\bar v\omega),Ld_0\omega$; their period lattice may be skew.

The longitudinal window in the $(A,B)$ coordinates has widths comparable to $H_A$ and $Yb$ (the precise comparison and inverse map are given below). Consequently the shorter longitudinal width sets the cubic angular scale $\delta\asymp(Yb)^{-1/3}$. After renormalizing a parent of width $D$ to unit width, the effective cone radius is $(D/\delta)^3$. This is a local change of scale, not a single global Taylor approximation. On the first and second generations we may take $b\asymp Y^{-1/2}D^{-2}$; together with $\delta=(Yb)^{-1/3}$ this produces successively the angular powers $1/6$ and $5/18$. At the last generation the small-power cap on the physical width gives the terminal angular scale $Y^{-1/3+O(\kappa)}$. This is the origin of the three grids in \eqref{circle:eq:three-grids}. In particular the same four-dimensional normal form can be used at several scales without changing the exact horizontal arithmetic.

\subsection{Finite-window cone inequalities}\label{circle:sec:finite-window}

We give the local estimates and their passage back to the original
variables. The square-sum estimate is used for both theorems; the
mixed-product estimate is needed only for Theorem~\ref{circle:thm:circle}.
Write $H=\operatorname{diag}(H_A,Yb)$, $y=(A,B)$ and
$\delta=(Yb)^{-1/3}\le D$. Let $G$ be a frozen parent sum, with
frequency vector
\[
 \xi(\lambda,s)=\lambda(1,s,(s-c)^{-1},(s-c)^{-2}),
\]
and let $G_I$ denote its restriction to a fixed child interval $I$
of width comparable to $\delta$. Its coefficients are fixed in
$(x,y)$, where $x$ is the horizontal variable in the coordinates of
Section~\ref{circle:sec:freeze}. Multiplying the coefficients of $G_I$ by
\[
 e\bigl((m_1\lambda+m_2(s-s_I)/\delta)/P\bigr),
 \qquad m=(m_1,m_2)\in\mathbb Z^2,
\]
for a fixed sufficiently large period $P$, defines $G_{I,m}$. These
modes depend on the angular grid but not on the physical cell.
Let $C$ be a longitudinal rectangle with center $y_C$ and widths
comparable to those of $H$. We shall use a nonnegative product weight
$P_y$ with arbitrarily small fixed compact Fourier support and
sufficiently rapid polynomial decay. Set
\[
 \mathcal A_C(f)=\int_{\mathbb T_\Lambda\times\mathbb R^2}
 f(x,y)P_y(H^{-1}(y-y_C))\,dx\,\frac{dy}{|\det H|},
\]
where $dx$ is probability Haar on the horizontal period lattice.
The square-sum and mixed-product estimates are, respectively,
\begin{equation}\label{circle:eq:window-square}
 \left(\fint_{\mathbb T_\Lambda\times C}|G|^q\right)^{1/q}
 \ll_\epsilon T^\epsilon
 \left(\sum_I\mathcal A_C(|G_I|^q)^{2/q}\right)^{1/2},
 \qquad 2\le q\le12,
\end{equation}
\begin{equation}\label{circle:eq:cap-pair}
 \fint_{\mathbb T_\Lambda\times C}|G|^8
 \ll_\epsilon T^\epsilon(D/\delta)^2
 \sum_{I,J,m,n}w_mw_n\,\mathcal A_C(|G_{I,m}|^4|G_{J,n}|^4),
\end{equation}
for a common summable sequence $w_m$. Constant subdivisions of the
radial and angular ranges, as described below, are harmless; the
bounds can be used for each such fixed subfamily separately.

\medskip\noindent\emph{Localization and plate geometry.}
Let $\tau=\delta/D$. A linear frequency map $\mathcal L$ sends
$\xi(\lambda,s)$ to $\rho\nu(r)$, where
\[
 \nu(r)=(1,r,r^2/2,r^3/6),\qquad
 \rho\asymp\lambda/(s-c)^2,
\]
and $r$ is an affine function of $(s-S)/D$ with fixed bounded
nonzero derivative. By a fixed change of scale we may keep $r$ in
a compact subinterval of $(0,1)$. The norm of $\mathcal L$ is
$O(D^{-3})$, by the polynomial basis in Section~\ref{circle:sec:freeze}.
We split the bounded ranges of $\lambda,s,c$ in advance into fixed
sufficiently small intervals and apply a scalar dilation on each
product, so that the radial coordinate lies in a compact subinterval
of the required annulus. The split in $\lambda,s$ is independent
of the physical cells; the split in $c$ just groups the cells.

Choose Schwartz functions $\phi,\psi$ on $\mathbb R^2$ with smooth
Fourier transforms in sufficiently small boxes about zero, with
$\psi$ bounded below in modulus on the required unit box. Apply the
Euclidean estimates to
\[
 F(x,y)=\phi(x/R_*)\psi(H^{-1}(y-y_C))G(x,y),
 \qquad R_*\ge Yb,
\]
after the linear change of frequency coordinates. In those coordinates
its Fourier support lies within $O(D^{-3}/(Yb))=O(\tau^3)$ of the
corresponding cone rays. More precisely, for a plate centered at $r_0$
use the matrix with columns
\[
 T_{r_0,\tau}=(\nu(r_0),\tau\nu'(r_0),
                      \tau^2\nu''(r_0),\tau^3\nu'''(r_0)).
\]
The inverse has norm $O(\tau^{-3})$ uniformly in $r_0$. For
$|r-r_0|\ll\tau$, the exact cubic Taylor formula gives
\begin{equation}\label{circle:eq:plate-frame}
 T_{r_0,\tau}^{-1}\rho\nu(r)
 =\rho\left(1,\frac{r-r_0}{\tau},
       \frac{(r-r_0)^2}{2\tau^2},\frac{(r-r_0)^3}{6\tau^3}\right).
\end{equation}
The enlargement in these plate coordinates has norm bounded by
\[
 O\bigl(\tau^{-3}D^{-3}(R_*^{-1}+(Yb)^{-1})\bigr)=O(1).
\]
By reducing the Fourier support of $\phi,\psi$ the enlargement can
be made smaller than any fixed positive constant. Thus the support
is in the natural cone plates, with angular mesh comparable to
$\tau$. If necessary we use a fixed multiple of $\tau$ and a
bounded number of separated subfamilies of child intervals to fit
exactly the plate conventions in the cited theorems. In particular,
all the intervals of the original child grid remain fixed. The case
$\tau\asymp1$ has only boundedly many children and follows directly
from the triangle inequality. The effective cone radius is
$R'\asymp\tau^{-3}$, and the cone is generated by
$\gamma_4'(r)=\nu(r)$, where
$\gamma_4(r)=(r,r^2/2,r^3/6,r^4/24)$.

Corollary~2.13 of \cite{KLO}, with $N=3$, now gives the square-sum
estimate for the localized child summands. Its exponent range is
$2\le q\le12$. The common linear-change Jacobian cancels.
To pass from Euclidean integrals to the horizontal torus, for any
continuous periodic function $f$ and any integrable Schwartz weight
$w$ we use
\begin{equation}\label{circle:eq:horizontal-mean}
 \lim_{R_*\to\infty}R_*^{-2}\int_{\mathbb R^2}w(x/R_*)f(x)\,dx
 =\left(\int_{\mathbb R^2}w\right)\int_{\mathbb T_\Lambda}f\,dx.
\end{equation}
For characters this is Fourier inversion and decay at nonzero
frequencies; uniform approximation proves the assertion in general.
The finite sums are bounded, and the vertical cutoff is integrable,
so dominated convergence also allows vertical integration. We obtain
\eqref{circle:eq:window-square}, majorizing the vertical Schwartz weight by
$P_y$. The identical argument in dimension three, with a single
vertical variable and the frame for $(1,r,r^2/2)$, gives the quadratic
cone square-sum estimate for $2\le q\le6$ at angular scale equal to
the inverse square root of the vertical window length.

\subsubsection{Mixed products (used only for the stronger theorem)}
For the GMO estimate the projections act on $F$, not on the
unlocalized exponential sum. We specify the uniformity needed for
these projections. On the small neighborhood of the exact cone
used here one may choose the smooth plate partition to depend only
on the angular ratio $\zeta_1/\zeta_0$, for normalized frequencies
$\zeta=(\zeta_0,\zeta_1,\zeta_2,\zeta_3)$. Indeed, take a smooth
partition in this ratio at mesh $\tau$, with supports strictly
inside the angular ranges of the overlapping GMO plates
\cite[(2.6)]{GMO}. To extend this choice off the small neighborhood,
put $r=\zeta_1/\zeta_0$ and
\[
 E_2=\zeta_2-\zeta_0r^2/2,\qquad
 E_3=\zeta_3-\zeta_0r^3/6-rE_2.
\]
Use smooth cutoffs in the interior of the radial annulus, in
$E_2/\tau^2,E_3/\tau^3$, and in the fixed interior angular range.
On their support $\zeta=\zeta_0\nu(r)+E_2\nu''(r)+E_3\nu'''(r)$
is in the corresponding plate. With small fixed Fourier support
in the preceding localization, these cutoffs are one on the
localized frequencies. Interpolating with a smooth adapted partition
on the rest of the cone gives an allowed partition. All these cutoffs
have uniformly bounded derivatives in the rescaled plate frame:
indeed, writing $\zeta=T_{r_0,\tau}z$ with $z=(z_0,z_1,z_2,z_3)$,
we have
\[
 \frac{r-r_0}{\tau}=\frac{z_1}{z_0},\quad
 \frac{E_2}{\tau^2}=z_2-\frac{z_1^2}{2z_0},\quad
 \frac{E_3}{\tau^3}=z_3-\frac{z_1z_2}{z_0}+\frac{z_1^3}{3z_0^2}.
\]
These functions and their fixed order derivatives are bounded on
the compact plate coordinates with $z_0$ separated from zero. This
construction avoids any assumption about derivatives of an
arbitrarily chosen partition.

Let $\sigma_\theta$ be its plate multiplier. After pulling it back
to the original frequency coordinates, its action on the term with
frequency $\xi$, apart from $e(\xi\cdot(x,y))$, is
\[
 \iint\widehat\phi(a)\widehat\psi(b')
 \sigma_\theta\bigl(\mathcal L(\xi+(a/R_*,H^{-1}b'))\bigr)
 e(a\cdot x/R_*+b'\cdot H^{-1}(y-y_C))\,da\,db'.
\]
Only boundedly many child intervals $I$ meet a given plate, and each
child meets boundedly many plates. On such an interval the integrand
has uniformly bounded derivatives of all fixed orders in
$(\lambda,(s-s_I)/\delta,a,b')$: for the frequency argument this is
exactly \eqref{circle:eq:plate-frame} and the bound on
$T_{r_0,\tau}^{-1}\mathcal L$ applied to the increments. After a fixed
smooth extension in the two cap variables, Fourier expansion and
integration by parts in all variables give coefficients bounded by
\[
 C_{j,k}(1+|m|)^{-j}
 (1+|x|/R_*+|H^{-1}(y-y_C)|)^{-k}
\]
for arbitrary fixed $j,k$, uniformly in the cell, plate and $R_*$.
In particular the coefficients multiply the static modes used in
$G_{I,m}$, not frequencies depending on $x$ or $y$.

For the majorant take a product $P_xP_y\le1$ of positive
one-dimensional weights in the four scaled coordinates. Each factor
can be a normalized integer power of the sum of two squared sinc
functions translated by half a period. This has arbitrarily small
fixed compact Fourier support after dilation and is comparable to
a reciprocal polynomial (the squared sine and cosine numerators
sum to one). The power can be chosen as large as required. Thus the
last coefficient bound is at most
$Cw_mP_x(x/R_*)P_y(H^{-1}(y-y_C))$ with $\sum_mw_m<\infty$.
By the inequality $(\sum a_i b_i)^4\le(\sum a_i)^3\sum a_i b_i^4$
for $a_i,b_i\ge0$, and bounded plate overlap, we have
\[
 \sum_\theta |F_\theta|^4
 \ll (P_xP_y)^4\sum_{I,m}w_m|G_{I,m}|^4.
\]
Theorem~5.3 of \cite{GMO} with $n=4,p=8$ bounds $\int|F|^8$
by $O_\epsilon(R'^{\epsilon+2/3})\int(\sum_\theta|F_\theta|^4)^2$.
Here $R'^{2/3}\asymp(D/\delta)^2$. Squaring the preceding
pointwise bound, using $(P_xP_y)^8\le P_xP_y$, and passing to the
torus by \eqref{circle:eq:horizontal-mean} gives \eqref{circle:eq:cap-pair}.
All the $R'^\epsilon$ losses are absorbed in $T^{O(\epsilon)}$.

Crucially, the right side now involves a band-limited weight and
static exponential sums integrated over the full vertical plane.
In a $2+6$ expansion of its mixed products the horizontal sum of
integer frequencies must be exactly zero, while the two vertical
frequency differences must lie in $H^{-1}\operatorname{supp}\widehat
P_y$. This follows by integrating each exponential, not by a
pointwise absolute-value estimate for its Fourier coefficients.
It remains valid after inserting any of the static modes.

\subsubsection{Reassembly in the original variables}
The change of coordinates is quantitatively reversible. Directly
from the formulas in Section~\ref{circle:sec:freeze},
\[
 \left|\frac{\partial(A,B)}{\partial(U,V)}\right|
 =U|z/(z-v')|^8,\qquad v'=\frac{zB}{zA+4B},\qquad
 U=A(1-v'/z)^4/(1-4v'/z).
\]
An original cell $C^0$ about $(U_i,c)$ of side lengths $H_A,b$
maps into a fixed multiple of the rectangle $C$ about $(U_i,0)$,
since $A/U=1+O((v')^2)$. Let $\mathcal Q$ denote the original
macrorectangle. For $0<\eta\ll\kappa$ the $Y^\eta$-dilate of $C$
pulls back into
\[
 |V-c|\ll Y^\eta b,\qquad |U-U_i|\ll Y^{2\eta}H_A,
\]
and there the Jacobian is comparable to $Y$. Indeed $A\asymp Y$,
$|B|\ll Y^{1+\eta}b$, and the inverse formulas give these bounds.
The pullbacks have overlap $O(Y^{3\eta})$ on the original grid.
They stay within a fixed enlargement $\mathcal Q^+$, since
$Y^\eta b=o(1)$ and $Y^{2\eta}H_A=o(Y)$. The positive distance
from the pole is maintained by taking the macrointervals initially
with a fixed margin.

We record precisely the order of the summations. For a fixed child
$I$, let $S_{I,a}$ denote the original sum with a coefficient array
$a$ of modulus at most one. Fix such an array and any previously
inserted static modes. Let $G_{C,I}$ be the corresponding frozen
sum in the cell $C$. On the enlarged rectangle we can recover it
from the original phase by removing the affine horizontal
translation and multiplying by the inverse residual exponential
from \eqref{circle:eq:freeze-identity}. The latter has derivatives in the
normalized parent variables bounded by $Y^{O_j(\eta)}$ at each fixed
order $j$, since $Yb^2D^4\ll1$. Its Fourier series has a common
summable majorant $Y^{O(\eta)}v_m$ with $\sum_m v_m\ll1$, by choosing
one fixed sufficiently large derivative order. The modes here are
functions of $(\lambda,(s-S)/D)$, independent of the cell. Jensen's
inequality, the measure comparison $dy\asymp Y\,dU\,dV$, and
$|\det H|=YH_Ab$ give, for each fixed mode and $2\le q\le12$,
\[
 \frac{|C^0|}{|\mathcal Q|}\mathcal A_C(|G_{C,I}|^q)
 \ll\frac{Y^{O(\eta)}}{|\mathcal Q|}
 \sum_m v_m\int_{\mathbb T_\Lambda\times\widetilde C^0}
 |S_{I,a_m}|^q\,dx\,dU\,dV+O(Y^{-A_0})\frac{|C^0|}{|\mathcal Q|}.
\]
Here $\widetilde C^0$ is the above pullback and each $a_m$ is the
fixed input array multiplied by a fixed frequency mode. The error
comes from the tail outside the enlarged rectangle: the number of
frequencies is polynomial in $Y$ in the ranges used below, and
choosing the fixed decay order of $P_y$ sufficiently large in
terms of $A_0,\eta$ bounds this tail by $O(Y^{-A_0})$. This is a
homogeneous estimate after factoring out the maximum coefficient
modulus. The tail may also be absorbed after taking the coefficient
supremum, since on a nonempty child that supremum is at least one.
The same estimate applies to the modes arising from freezing the
original parent on $C^0$; their common majorant is bounded by
Section~\ref{circle:sec:freeze}.

Summing this inequality over $C^0$ first, bounded overlap gives
\begin{equation}\label{circle:eq:window-reassembly}
 \sum_{C^0}\frac{|C^0|}{|\mathcal Q|}\mathcal A_C(|G_{C,I}|^q)
 \ll Y^{O(\eta)}\sup_{|a|\le1}
       \fint_{\mathbb T_\Lambda\times\mathcal Q^+}|S_{I,a}|^q
       +O(Y^{-A_0}).
\end{equation}
The common Fourier majorants are summed before the supremum is
applied. In the square-sum estimate the additional exchange of
norms is Minkowski's inequality
$\ell^q_C(\ell^2_I)\le\ell^2_I(\ell^q_C)$ for $q\ge2$.
For mixed products we retain the full band-limited integral when
imposing the frequency restrictions for separated children.
For the near pairs we first bound the mixed product by the sum of
two individual eighth powers and then use
\eqref{circle:eq:window-reassembly}. Thus no vertical restriction or
unfreezing is performed before the Fourier support test. A fixed
number of iterations uses only nested fixed macro-enlargements;
$\eta\ll\kappa\ll\epsilon$ absorbs their power losses.

\section{Twelfth moment: separation of rational rays}
\label{circle:sec:local}

We use the variables in \eqref{circle:eq:static-reduction}. Thus
\(1\le t\ll W\), \(L\asymp Wt\), \(d_0=t^{-2}\), and the terms of
the sum are indexed by \(\ell\asymp L\) and \(h\in\mathbb Z\).
The slope \(s=(h/\ell-\bar v)/d_0\) belongs to a fixed bounded
interval. The rectangle \(U\asymp Y,\ V\in\mathcal V\) has side
lengths comparable to \(Y\) and one, respectively. Throughout it the
differences \(s-V\) have the same sign and are bounded away from zero
and infinity. Put \(\lambda=\ell/L\) and write
\[
 S=\sum_{\ell,h}c_{\ell h}
 e\bigl(\ell\alpha+h\omega+\lambda U/(s-V)\bigr).
\]
All norms use probability measure on the two horizontal circles and
normalized Lebesgue measure on the vertical rectangle. The coefficients
are arbitrary fixed complex numbers of modulus at most one.

\begin{proposition}\label{circle:prop:static-spacing}
If $Y\gg W^4$, with $2\le W,Y,L\ll T^{O(1)}$, then
\begin{equation}\label{circle:eq:static-twelve}
 \frac{\|S\|_{12}}{Wt}\ll_\epsilon T^\epsilon
 (1+W^2Y^{-1/3})^{1/4}.
\end{equation}
The constant is uniform under the preceding hypotheses on the slope interval and on $s-V$.
\end{proposition}

\begin{proof}
Take nested angle grids of widths \(\delta_j=Y^{-a_j}\), where
\begin{equation}\label{circle:eq:three-grids}
 (a_0,a_1,a_2,a_3)=(0,1/6,5/18,1/3),\qquad
 B_j=\delta_{j-1}/\delta_j,\qquad M_j=W^2\delta_j .
\end{equation}
Rounding grid sizes to powers of two changes the bounds by absolute
constants. On a parent of width \(D=\delta_{j-1}\) use \(V\)-intervals
of widths \(b_1=Y^{-1/2}, b_2=Y^{-1/6}, b_3=Y^{-\kappa}\)
and a common first vertical length \(H_A=Y^{1-\kappa}\).
Here \(0<\kappa\ll\epsilon\).
The three exponents express the two conditions
\(Y b_j^2D^4\ll1\) and \(\delta_j\asymp(Yb_j)^{-1/3}\):
the former controls the remainder in \eqref{circle:eq:freeze-identity} and
the latter gives the child width for the frozen cubic cone.
At the last step the width is \(Y^{-(1-\kappa)/3}\); below we suppress
the resulting factors \(Y^{O(\kappa)}\). All estimates below use a
bounded number of sums, products and fixed powers of the widths.
We use the actual last width for the Fourier support test.

Write the reduced fraction \(h/\ell=u/v\) with \(v>0\), and consider
one dyadic range \(g\le L/v<2g\). Values \(g\asymp1\) include
\(v\asymp L\). Each ray contains \(O(g)\) points. Two distinct slopes
in this range differ in \(s\) by at least a constant times
\(g^2/(d_0L^2)\asymp g^2/W^2\), by the nonzero integer determinant
of the two reduced fractions. Thus an interval of width \(D\) contains
\(O(1+W^2D/g^2)\) rays, including its endpoints. On a single ray the
horizontal frequency pairs are distinct. Interpolating horizontal
orthogonality with the counting bound gives the \(L^q\) norm
\(O(g^{1-1/q})\), uniformly in the vertical variables.

On applying the cubic cone square-sum inequality at each of the three
scales, the resulting upper bound is \(T^\epsilon\) times the
\(\ell^2\) sum of the individual last-cap norms, with independent
static weights on the caps. Indeed the cell norms are summed in
\(\ell^q\) and
\[
 \left(\sum_C\Big(\sum_I z_{CI}^2\Big)^{q/2}\right)^{1/q}
 \le \left(\sum_I\Big(\sum_C z_{CI}^q\Big)^{2/q}\right)^{1/2}.
\]
The cell measures can be incorporated in \(z_{CI}\); the reassembly
after \eqref{circle:eq:cap-pair} applies to the individual positive
integrals on the right. Here the cubic cone estimate is
\cite[Corollary~2.13]{KLO} with \(N=3\) and \(q=12\).

In the range used for Theorem~\ref{circle:thm:barrier}, $Y/W^6$ grows by a fixed power of $T$. Choose $\kappa$ smaller than this margin. The last caps have width $Y^{-(1-\kappa)/3}\ll W^{-2}$, so each contains only a bounded number of distinct rays. The preceding separation and square-sum bound then immediately give
\[
 \|S_g\|_{12}\ll_\epsilon T^\epsilon g^{11/12}(1+W^2/g^2)^{1/2}
 \ll_\epsilon T^\epsilon(W+L^{11/12}).
\]
Here $S_g$ is the portion in the indicated multiplicity range. This is the elementary arithmetic mechanism sufficient for crossing $5/16$. The following paragraph treats the more general range needed for the stronger theorem.

For \eqref{circle:eq:static-twelve} we use the same square-sum argument for
every \(g\). At fixed \(V\) the three frequencies are
\(\lambda(1,s,1/(s-V))\). After factoring out \(\lambda/(s-V)\),
the remaining entries span the quadratic polynomials. A linear change of coordinates
therefore gives a quadratic cone, after splitting into a fixed number
of pieces to keep the radial parameter in a compact interval. On a
last cap the \(U\)-window of length \(\asymp Y\) permits subdivision
to width \(W^{-2}\), since \(Y\gg W^4\). When the last cap is already
narrower, no subdivision is needed. The finite-window square-sum
inequality with \(N=2,q=6\) gives \(T^\epsilon e_I^{1/2}g^{5/6}\)
for the sixth norm on a cap containing \(e_I\) rays: at most a bounded
number of rays meet each subinterval of width \(W^{-2}\).
The supremum bound is \(O(e_Ig)\). Interpolating the two bounds gives
\(T^\epsilon e_I^{3/4}g^{11/12}\) for its twelfth norm. As
\(\max_I e_I\ll1+M_3/g^2\) and \(\sum_Ie_I\ll1+W^2/g^2\),
the square sum over last caps is at most
\[
 T^\epsilon g^{11/12}(1+M_3/g^2)^{1/4}(1+W^2/g^2)^{1/2}
 \ll T^\epsilon(1+M_3)^{1/4}(W+L^{11/12}).
\]
Summing the logarithmically many \(g\)-ranges proves
\eqref{circle:eq:static-twelve}.

\end{proof}

\section{Pairs of Farey arcs}\label{circle:sec:secondspacing}

A good moment bound, by itself, does not yet give a good bound for the original sum. The Farey sample points may cluster exactly where the Fourier sum is large. We must now turn to the other side of the large sieve: the first-spacing estimate controls a norm with respect to Lebesgue measure, whereas its transfer to the arcs requires an arithmetical count. We give this estimate in two of the four sampling coordinates. Write \(n_Q\) for the number of arcs in the denominator range \(q\asymp Q=tR\), counted with their original multiplicities. Throughout this section, \(Y=HN/R^2\) and \(W=H/R\).

\begin{lemma}\label{circle:lem:pairs}
Let \(X_0\ge1\), \(q\asymp Q\), \(B\asymp X_0Q\), and let \(\mathcal A\) be a set of coprime positive integer pairs \((q,B)\), of size \(n\). Write \(\bar B\) for the multiplicative inverse of \(B\) modulo \(q\). For fixed implied constants, let \(\mathcal B\) count the ordered pairs in \(\mathcal A^2\) satisfying
\begin{equation}\label{circle:eq:pairconditions}
 \left\|\frac{\bar B}{q}-\frac{\overline{B'}}{q'}\right\|
 \ll \frac{R^2}{YQ^2},\qquad |qB-q'B'|\ll X_0Q^2/Y .
\end{equation}
For \(Q=tR\), \(t\ge1\), and \(Y\ge2\),
\begin{equation}\label{circle:eq:pairbound}
 \mathcal B\ll n(1+X_0/Y)+X_0^2(1+t^2)(R^2/Y)^2.
\end{equation}
\end{lemma}

\begin{proof}
Complete each pair to a matrix of determinant one by setting
\[
 g=\begin{pmatrix}\bar B&(\bar B B-1)/q\\q&B\end{pmatrix},
 \qquad 0\le\bar B<q .
\]
For the primed point add an integral multiple of the lower row to the upper row to realize the distance modulo one. There are boundedly many choices. Put
\[
 g^{-1}g'=\begin{pmatrix}u&b\\v&x\end{pmatrix},\qquad
 q'=qu+Bv,\qquad B'=qb+Bx .
\]
The first condition of \eqref{circle:eq:pairconditions} gives \(|v|\ll Z=R^2/Y\).
If \(v=0\), the two reduced fractions coincide modulo one, so \(q'=q\) and \(B'\equiv B\bmod q\). The second condition gives \(O(1+X_0/Y)\) choices for \(B'\).

On a dyadic range \(C\le |v|<2C\), \(C\ge1\), the identities \(u=(q'-Bv)/q\) and \(x=(q+vB')/q'\) give \(|u|,|x|\ll X_0C\). Choose \(u,v\) in \(O(X_0 C^2)\) ways. Since \(ux-vb=1\), \(x\) belongs to one class modulo \(|v|\), giving \(O(X_0)\) choices, and \(b\) is then determined. For a fixed matrix put \(\nu=B/q\). The second test becomes \(|F(\nu)|\ll X_0/Y\), where
\[
 F(\nu)=(u+v\nu)(b+x\nu)-\nu,\qquad F'(\nu)=2v(b+x\nu).
\]
On the interval where \(b+x\nu=B'/q\asymp X_0\), the derivative has fixed sign and magnitude \(\gg C X_0\). The permitted \(\nu\) therefore occupy an interval of length \(O((CY)^{-1})\). Distinct reduced fractions \(B/q\) have spacing \(\gg Q^{-2}\). Each matrix contributes \(O(1+Q^2/(CY))\) first points and each determines the next lower row. Summing over dyadic \(C\ll Z\) gives \(O(X_0^2(Z^2+ZQ^2/Y))\), with an empty sum allowed. This proves \eqref{circle:eq:pairbound}.
\end{proof}

For the reciprocal phase the rational \(a/q\) selected by the derivative determines the positive integer \(B=j_0q-a\), where \(j_0\) is the integer added to the derivative in \cite[(5.1)--(5.3)]{CGZZ}. Here \(X_0=T/M^2\), and \(M\alpha\in\{0,1/4,-1/4\}\) is the shift in the denominator of the reciprocal phase. The first coordinate is \(-\bar B/q\bmod1\). At the point \(\xi\) with derivative \(a/q\) one has \(\xi+M\alpha=\tfrac12\sqrt{Tq/B}\). At the nearest integer \(m_I\),
\[
 \gamma_Iq^3=\frac{Tq^3}{4(m_I+M\alpha)^3}
 =2T^{-1/2}(qB)^{3/2}(1+O(M^{-1})).
\]
The first and second tests in \cite[(5.9)]{CGZZ} imply \eqref{circle:eq:pairconditions}, since \(Y\ll M\) in the ranges below. Each rational occurs in at most two of the derivative intervals used to select it: their interiors are disjoint and the derivative is strictly monotone. Thus \eqref{circle:eq:pairbound} applies to the original indices, with a bounded multiplicity factor.

Set \(\rho=HT/M\). The particular length \(N\asymp M\rho^{-2/5}\) results from balancing the off-diagonal term in \eqref{circle:eq:pairbound} against \(n_0=M/N\). Indeed
\[
 X_0 R^2\asymp n_0,\qquad Y\asymp\rho(N/M)^2.
\]
The balance \(n_0^2/Y^2\asymp n_0\) gives this length. If \(X_0\ll Y\), then \(n_Q\ll n_0t^{-2}\) by \cite[(5.7)]{CGZZ}, and hence
\begin{equation}\label{circle:eq:deepBQ}
 B_Q\ll n_0t^2.
\end{equation}
In the remaining range we use the second estimate of \cite[Lemma~8.1]{Watt} at the actual height. Let \(N_{\rm I},N_{\rm II},N_{\rm III}\) be the three lengths in \cite[(5.1)]{CGZZ} and put
\[
 \mathfrak b=\frac{M^2R^4}{H^2N^4}(Q/H)^{2/3}.
\]
With \(N\ll N_{\rm III}\) and \(H^2N^3\ll MR^4\) (with the fixed constant required in \cite[(8.14)]{Watt}), the estimate needed is
\begin{equation}\label{circle:eq:wattext}
 B_Q\ll_\epsilon T^\epsilon\mathfrak b
  \left(1+(N/N_{\rm II})^{7/3}t^{-2/3}\right).
\end{equation}
For clarity, take the modulus in Watt's lemma equal to one and his parameters \((M_*,H_*,T_*)=(2M,2H,2T)\). The arc point and the four widths agree with \cite[(5.8)--(5.9)]{CGZZ} up to constant factors. In \cite[(8.11), (8.22)]{Watt} subdivide the first coordinate with \(V=1+4\Delta_1 Q^2\), where \(\Delta_1 Q^2\asymp R^4/(HN)\asymp (N_{\rm III}/N)^3\). Cauchy's inequality costs \(O(V)\). The second bound in \cite[(8.16)]{Watt} does not require his (8.15). The additional term relative to \(\mathfrak b\) is \(O((HN/R^2)(H/Q)^{2/3}NR^2/M)=O((N/N_{\rm II})^{7/3}t^{-2/3})\). Fixed dilations of the widths cost a bounded factor by covering and Cauchy's inequality, using the logarithm of the second coordinate. At the standard length specified in \cite[(5.1)]{CGZZ}, their (5.10) gives \(B_Q\ll_\epsilon T^\epsilon\mathfrak b\).

\section{The first bound: twelfth moment and Farey spacing}\label{circle:sec:barrierproof}

\begin{proof}[Proof of Theorem~\ref{circle:thm:barrier}]
Let \(\beta_0=34/109\), \(s_0=7\beta_0/2-1=10/109\), and write
\(\rho=T^p,\ M=T^m,\ H=T^h\), so that \(h=m+p-1\). By the reduction in Section~\ref{circle:sec:overview}, with cutoff \(\lfloor MT^{-\beta_0}\rfloor\), we have \(m\le1/2\) and \(p\le1-\beta_0\). The two classical exponent pairs \((2/7,4/7)\) and \((13/31,16/31)\) (see \cite{GK} or \cite[(2.2)]{CGZZ}) give
\[
 \frac{|S|}{H}\ll_\epsilon T^\epsilon
 \min\{(HT)^{2/7},\rho^{13/31}M^{3/31}\}+O(1).
\]
Here the usual additional term \(M^2/(HT)\) is at most one. Consequently we are done when \(h\le s_0\) or \(p\le p_0=137/218\), since
\[
 \frac{2(1+s_0)}7=\frac{13p_0+3/2}{31}=\beta_0.
\]
Let \(p_1=70/109\). The remaining range is divided at \(p_1\).

\medskip\noindent\textit{The new twelfth-moment range.}
For \(p_0\le p\le p_1\) and \(1-p+s_0\le m\le1/2\), take
\[
 N\asymp M\rho^{-2/5},\quad R^2\asymp M^3/(NT),\quad n_0=M/N.
\]
In the notation \(N=T^n, R\asymp T^r, W\asymp T^w, Y\asymp T^y\), the power exponents are
\begin{equation}\label{circle:eq:barrier-powers}
 n=m-2p/5,\quad r=m+p/5-1/2,\quad
 w=4p/5-1/2,\quad y=p/5.
\end{equation}
All comparisons are up to fixed multiplicative constants. The following are exact minima of the indicated affine expressions over this closed trapezoid (obtained at its four vertices):
\[
\begin{array}{c|c@{\qquad}c|c}
 n-1/10&101/1090&r&17/218\\
 h-r&3/1090&n-h&11/109\\
 m-n&137/545&2r-h&7/109\\
 4m-h-3n-1&137/1090&n-r-2w&19/218\\
 y+2m-1&3/109&y-6w&5/109\\
 m-y&35/109&&
\end{array}
\]
Thus the hypotheses of Sections~\ref{circle:sec:sampling} and \ref{circle:sec:transfer} hold with power margins; in particular \(N/R\gg W^2\), \(X_0\ll Y\ll M\), and \(Y\gg W^6\). The exponent of \(H^2N^3/(MR^4)\) is zero. If a small fixed constant is required in the inherited Farey hypotheses, choose the fixed constant in \(N\asymp M\rho^{-2/5}\) sufficiently small: this ratio is proportional to \(N^5\) at fixed \(H,M,T\), so the condition is achieved without changing any exponent. The radius convention for \(R\) and the phase derivative hypotheses are those in \cite[(5.2)--(5.3)]{CGZZ}.

By \eqref{circle:eq:deepBQ}, \(B_Q\ll n_0t^2\) and \(n_Q\ll n_0t^{-2}\). Also \(P\asymp W^2Y^2t^2\asymp W^2n_0t^2\). By \eqref{circle:eq:static-twelve} and \eqref{circle:eq:static-reduction}, the common normalized norm \(D_{12}=\sup_\mu\|F_\mu^*\|_{12,\#}/\sqrt{KL}\) is \(\ll_\epsilon T^\epsilon t\). Applying \eqref{circle:eq:sampling} with \(q=12\), multiplying by \(R^2\sqrt{KL}/(HQ)\asymp\sqrt{N/H}\), we obtain for each denominator block the bound
\[
 \frac{M}{\sqrt{HN}}W^{1/6}t^{-4/3}D_{12}
 \ll_\epsilon T^\epsilon\frac{M}{\sqrt{HN}}W^{1/6}t^{-1/3}.
\]
The transformation errors in Section~\ref{circle:sec:sampling} are dominated by the same bound after summation over denominators. Summing the blocks and substituting \eqref{circle:eq:barrier-powers} gives
\begin{equation}\label{circle:eq:barrier12}
 \frac{|S|}{H}\ll_\epsilon T^{5/12-p/6+\epsilon}\le T^{\beta_0+\epsilon}.
\end{equation}
The final inequality uses \(p\ge p_0\), and equality of the exponents holds at \(p=p_0\).

\medskip\noindent\textit{The larger-oscillation range.}
For \(p_1\le p\le1-\beta_0\) and \(h\ge s_0\), use the three standard lengths of \cite[(5.1)]{CGZZ} and their distribution-based estimate (5.4), not their Sections 3--4. Put \(\tau=1-p\). To justify use at these slightly different endpoints, the size computations of their Section 5.2 apply with \(s=s_0\) and \(\tau\in[34/109,39/109]\). The three candidate exponents of \(N\) have lower bounds
\[
 \tau+s_0+(22\tau-17)/35,\quad (6\tau+s_0-1)/7,\quad
 (6\tau+5s_0-2)/3.
\]
The upper bounds for the powers of \(H/R^2,H/N,R/H,N/M,HN^3T/M^4,H^2N^3/(MR^4)\) are respectively the maxima of the pairs
\[
\begin{gathered}
 ((8-33\tau)/70,(1-3\tau-s_0)/3),\quad
 ((17-57\tau)/35,(2-6\tau-2s_0)/3),\\
 (3(8\tau-3)/35,(3\tau-2s_0-1)/6),\quad
 ((22\tau-17)/35,(-\tau-6s_0-1)/7),\\
 ((31\tau-16)/35,(\tau-1)/5),\quad ((8\tau-3)/7,(8\tau-3)/16).
\end{gathered}
\]
At the two endpoints the least of the lower bounds is respectively \(12/109,135/763\), and the largest upper bound is respectively \(-1/109,-15/1744\). Affinity verifies the inequalities throughout. In particular the standard Farey and Watt hypotheses used in (5.4) are satisfied. This verification does not invoke their middle-range pair count.

The two terms of (5.4) are \(A=M(HN)^{-1/2}W^{2/9}\) and \((H/M)^{1/2}A^{3/2}\). By (5.5) of the same reference, the first term is bounded by the sum of powers with exponents \((10-p)/30\), \((2m+1)/6\) (only if \(10m<5-p\)), and \((14-4p-7m)/27\). The first is at most \(\beta_0\) since \(p\ge p_1\); in its branch the second is no larger than the first. The third is at most
\[
 \frac{7+3p-7s_0}{27}\le
 \frac{10-3\beta_0-7s_0}{27}=\beta_0.
\]
Since \(H/M=T^{-\tau}\) with \(\tau\ge\beta_0\), the second term of (5.4) is also \(O(T^{\beta_0})\). This proves the required bound on all dyadic blocks. The Fourier reduction concludes the proof for both errors. Notice what has happened: the entire intermediate range has been absorbed into the Farey-based method itself. The next section asks how much further the same frequency geometry can take us.
\end{proof}

\begin{remark}
The overlap calculation is transparent: the classical bound \((13p+3/2)/31\) increases in \(p\), whereas the new twelfth-moment bound \(5/12-p/6\) decreases. Their intersection is \(p_0\), not the old transition \(5/8\). At the balanced length, \(W=T^{4p/5-1/2+o(1)}\) and \(Y=T^{p/5+o(1)}\). The inequality \(Y\gg W^6\) near this transition is the reason the high moment is available without a further power cost. The separation mechanism of Section~\ref{circle:sec:local} and the determinant-one count of Section~\ref{circle:sec:secondspacing} are both essential to this argument. The eighth-moment calculation below is not used.
\end{remark}

\section{Eighth moment: high-order vanishing and integer strips}\label{circle:sec:eight}
The twelfth-moment argument in Section~\ref{circle:sec:local} uses the nonzero determinant of two distinct reduced slopes. Its most favorable range is $Y\gg W^6$, where the terminal cubic cap is fine enough to resolve distinct rays. In the range relevant to our stronger bound this separation is no longer available uniformly. A cap can contain several distinct rational slopes, so it is necessary to understand their additive relations rather than just count the rays.

We now exploit the fourth frequency function in a different way. The key observation is that a signed frequency relation is a linear functional on a four-dimensional space of rational functions. We can choose the test function in this space to have a prescribed high-order zero. A carefully chosen zero suppresses one group of frequencies, and the remaining terms then satisfy an additional arithmetic constraint. This is the part of the proof in which the geometry of the cubic cone yields more than a generic moment estimate. We return to the notation of Section~\ref{circle:sec:local}.

\begin{proposition}\label{circle:prop:static-eight}
For $Y=W^\zeta$, $10/3\le\zeta\le51/10$, and $2\le W,Y,L\ll T^{O(1)}$, under the standing hypotheses on the slope interval and $s-V$,
\begin{equation}\label{circle:eq:static-eight}
 \frac{\|S\|_8}{Wt}\ll_\epsilon T^\epsilon
 (1+W^2Y^{-1/2})^{1/4}(1+W^2Y^{-9/16})^{1/8}.
\end{equation}
\end{proposition}

We give the proof in stages. After cone localization the eighth power gives a product of two
fourth powers on angular intervals. Estimating each interval by its
total number of points disregards how the two sums can have opposite
horizontal frequencies. We pass to a second power on one interval
and a sixth power on the other. The second power has just two
endpoints. A function with a triple zero on the second interval then
constrains the difference of these endpoints to a narrow strip in
\(\mathbb Z^2\). The center of the strip is independent of the
vertical cell used to linearize the phase. This is the point to watch closely: a narrower strip for each cell would not, by itself, give the required averaged bound. It is this independence that permits counting the strips over the whole slope interval.

\begin{proof}
\medskip\noindent\emph{Step 1: multiplicities and a local sixth moment.}
Use the grids of \eqref{circle:eq:three-grids}, the same physical windows, and the dyadic multiplicity $g$ from the preceding twelfth-moment proof. The cubic square-sum estimate and the cell reassembly also apply with $q=8$. 
For \(g>\sqrt{M_3}\) each last cap contains \(O(1)\) rays, so the
eighth norm is at most
\[
 T^\epsilon g^{7/8}(1+W^2/g^2)^{1/2}
 \ll T^\epsilon(W+L^{7/8}).
\]
We may therefore restrict to \(g\le\sqrt{M_3}\) in the proof of
\eqref{circle:eq:static-eight}. In particular every child of width \(\delta_j\)
contains \(O(M_j/g^2)\) rays and \(O(M_j/g)\) points.

The sixth moment will control the group that is not being isolated by the polynomial test. It is important to obtain a bound for this group which is uniform in its horizontal Fourier coefficient. We first estimate its zero coefficient, the sixth moment itself.
Use the frozen vertical coordinates \(A,B\) of \eqref{circle:eq:freeze-identity},
and fix \(B\). The \(B\)-phase can be absorbed into the coefficients.
The first vertical phase is \(\lambda A/(s-c)\), where \(c\) is the
physical cell center. The same quadratic cone estimate now splits
each child of width \(\delta=\delta_j\) to width \(H_A^{-1/2}\).
This follows also directly by normalizing the child to unit width:
the change of polynomial basis enlarges a vertical frequency increment
by \(O(\delta^{-2})\), so an increment of size \(H_A^{-1}\)
is admissible at the rescaled radius \(H_A\delta^2\).
Put \(R_0=1+W^2Y^{-1/2}\). For the numbers \(n_i\) of rays in
the subintervals we have
\(\max n_i\ll Y^{O(\kappa)}(1+R_0/g^2)\) and
\(\sum n_i\ll M_j/g^2\). The sixth norm on one subinterval is
\(O((n_i g)^{5/6})\) by horizontal orthogonality and the supremum
bound. Cubing the sum of its squared bounds, and using
\(\sum n_i^{5/3}\le(\max n_i)^{2/3}\sum n_i\), gives
\begin{equation}\label{circle:eq:child-six}
 \fint |S_I|^6\ll_\epsilon
 T^\epsilon M_j^3g^{-1}(1+R_0/g^2)^2
 \ll T^\epsilon M_j^3 R_0^2.
\end{equation}
Here the average includes both horizontal variables and a translated
\(A\)-interval of length \(H_A\). The estimate applies also with the
decaying product weight of \eqref{circle:eq:cap-pair}, by summation over
translates. With \(V\) fixed it holds for the original phase on a
last cap, by the same argument with \(c=V\).

\medskip\noindent\emph{Step 2: the four constraints and the two-point difference.}
Consider two children \(I,J\) of one parent whose centers
\(u=s_I,v=s_J\) are separated by \(|u-v|=k\delta\).
Write \(r_I=\bar v+d_0u,\ r_J=\bar v+d_0v\).
For \(k\) larger than a fixed constant, bound the \(4+4\) product
in \eqref{circle:eq:cap-pair} by the half-sum of the \(2+6\) and \(6+2\)
products. Explicitly, for nonnegative $A_1,A_2$,
\[
 A_1^4A_2^4\le\tfrac12(A_1^2A_2^6+A_1^6A_2^2).
\]
This change of moment is useful because one group now consists of precisely one positive and one negative frequency, rather than two of each. By symmetry take $I$ as that group, with endpoints $(\ell_+,h_+)$ and $(\ell_-,h_-)$. Expand the $2+6$ moment against the positive band-limited weight.
For a surviving tuple, if \(\mathcal D(f)=\sum\pm\lambda f(s)\)
denotes its total signed difference, horizontal orthogonality and
vertical Fourier support imply
\[
 \mathcal D(1)=\mathcal D(s)=0,\qquad
 |\mathcal D((s-c)^{-1})|+|\mathcal D((s-c)^{-2})|\ll\delta^3.
\]
The first two conditions are exact because the horizontal integration is over the integer torus. The remaining two are approximate: the Fourier support of the vertical weight confines their differences to $O((Yb)^{-1})=O(\delta^3)$. These constraints act on any element of $\mathcal V_c$ in Section~\ref{circle:sec:freeze}. In particular, if $P(s)=a_0+a_1s+a_2(s-c)^{-1}+a_3(s-c)^{-2}$, then
\[
 |\mathcal D(P)|\ll (|a_2|+|a_3|)\delta^3.
\]
This is the point at which the analytic cone estimate becomes an algebraic problem.

Let $a=\ell_+-\ell_-$ and $b'=h_+-h_-$ for the two endpoints in $I$. We first need separate control of their radial difference and their angular difference. A single triple-zero test will ultimately control a combination of the two, but it cannot by itself control the signed Taylor remainder. We therefore begin with two Hermite interpolation functions. To construct them put \(d=v-u,\ z=(s-u)/d,\ q_0=u-c\), and define
\[
 P_0(s)=\frac{q_0^2(1-3z^2+2z^3)+2q_0d(z-2z^2+z^3)}{(s-c)^2},
 \qquad P_1(s)=\frac{q_0^2d(z-2z^2+z^3)}{(s-c)^2}.
\]
These are the usual cubic Hermite basis polynomials, adjusted by $(s-c)^2$ so that they belong to $\mathcal V_c$. They satisfy
\[
\begin{array}{c|rrrr}
 &P(u)&P'(u)&P(v)&P'(v)\\ \hline
 P_0&1&0&0&0\\
 P_1&0&1&0&0
\end{array}
\]
Indeed, the numerator of $P_0$ has value $q_0^2$ and derivative $2q_0$ at $u$, whereas the numerator of $P_1$ has value zero and derivative $q_0^2$. Both numerators vanish to second order at $v$. In the basis
\(1,s,(s-c)^{-1},(s-c)^{-2}\), the last two coefficients are
\(O(|d|^{-3})\) for \(P_0\) and \(O(|d|^{-2})\) for \(P_1\),
by polynomial division. Their second derivatives within the two
caps are \(O(|d|^{-2})\) and \(O(|d|^{-1})\), directly from the displayed polynomials. Applying the preceding bound for $\mathcal D(P)$, the errors from evaluating either test on the six points in $J$ are at most $O(\delta^2/|d|^2)$ and $O(\delta^2/|d|)$, respectively. The same Taylor bounds apply to the two points of $I$ after subtracting their constant or linear main terms. Thus
\[
 \frac{|a|}{L}\ll \frac{\delta^3}{|d|^3}+\frac{\delta^2}{|d|^2},\qquad
 |\sigma|\ll\frac{\delta^3}{|d|^2}+\frac{\delta^2}{|d|}.
\]
With $|d|=k\delta$ and $k\gg1$, this gives
\[
 |a|/L\ll k^{-2},\qquad
 |\sigma|=\left|\lambda_+(s_+-u)-\lambda_-(s_--u)\right|
 =\frac{|b'-r_Ia|}{Ld_0}\ll\delta/k .
\]
In particular $|s_+-s_-|\ll\delta/k$. To see this explicitly, use
\[
 \sigma=\lambda_+(s_+-s_-)+(a/L)(s_--u),\qquad |s_--u|\ll\delta,
\]
and $\lambda_+\asymp1$. We have obtained a preliminary thin region for the two integer differences. The next step strengthens this control by exploiting a different vanishing condition.

\medskip\noindent\emph{Step 3: the triple-zero test and a cell-independent strip.}
The preceding tests vanish to order two at the center of $J$. In the same four-dimensional space we can impose a zero of order three at $v$. This is the algebraic observation on which the improvement rests. Take
\[
 F(s)=\frac{(s-v)^3}{(s-c)^2},\qquad F(v)=F'(v)=F''(v)=0.
\]
There is a methodological parallel with the use of prescribed high-order vanishing in Green's presentation of the Landau--Siegel zero argument \cite[Section~3 and Appendix~A]{GreenSiegel}, discussed by Tao \cite[Section~2]{TaoSiegel}. In that setting, resultants bound the total multiplicity of zeros of a polynomial of controlled degree, while a basis adapted to Frobenius yields extra divisibility. Here the signed frequency functional and Hermite interpolation turn a prescribed high-order zero into an integer strip. We use no resultants or zero-free-region theorem in the present proof.

The coefficients of $F$ in the same basis
are bounded, and \(F=O(\delta^3)\) on \(J\). We obtain
\(|\lambda_+F(s_+)-\lambda_-F(s_-)|\ll\delta^3\).
The crucial issue is the accuracy with which we can linearize the two surviving terms. Taken separately, the two quadratic Taylor errors can have size $O(|d|\delta^2)$, larger than the required $O(\delta^3)$ by a factor $k$. We must estimate their signed difference instead. On $I$ the remainder $E_1$ after the linear Taylor polynomial of $F$ at $u$ has size \(O(|d|\delta^2)\) and derivative
\(O(|d|\delta)\). Its signed two-term difference is bounded by
\[
 O\bigl(|d|\delta^2 |a|/L+|d|\delta |s_+-s_-|\bigr)=O(\delta^3).
\]
Thus \(|F(u)a/L+F'(u)\sigma|\ll\delta^3\), where \(\sigma\) in
this identity is signed. Direct differentiation gives
\[
 |F'(u)|\asymp |d|^2,\qquad
 \frac{F(u)}{F'(u)}=
 \frac{(u-v)(u-c)}{(u-c)+2(v-c)}
 =\frac{u-v}{3}+O(d^2).
\]
The common sign of $u-c,v-c$ bounds the denominator away from zero. More explicitly, the difference of the displayed quotient from $(u-v)/3$ is
\[
 \frac{2(u-v)^2}{3\big((u-c)+2(v-c)\big)}.
\]
This is where the dependence on the freezing center is reduced to a quadratic error in the separation. Dividing the signed relation by $F'(u)$ therefore gives
\[
 \left|\sigma+\frac{u-v}{3}\frac aL\right|
 \ll \frac{\delta^3}{|d|^2}+|d|^2\frac{|a|}{L}
 \ll \frac{\delta}{k^2}+\delta^2.
\]
Here it is essential to use the first estimate of Step 2 for $a$. Since $Ld_0\sigma=b'-r_Ia$ and $d_0(u-v)=r_I-r_J$, multiplying by \(Ld_0\) and using \(|d|^2|a|\ll L\delta^2\) gives
\begin{equation}\label{circle:eq:triple-strip}
 |a|\ll A_0=L/k^2,\qquad |b'-r_*a|\ll E_0
 =Ld_0(\delta/k^2+\delta^2),\qquad r_*=(2r_I+r_J)/3 .
\end{equation}
This is stronger than just a bound on the distance of two slopes. It confines the two-dimensional integer difference $(a,b')$ to a thin strip, and the slope $r_*=(2r_I+r_J)/3$ of that strip has no dependence on the physical center $c$. The smaller width and the independence of $c$ must both be kept: they are what makes an averaged arithmetic bound possible. Figure~\ref{circle:fig:triple-zero} illustrates the mechanism.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\begin{scope}
 \draw[->,phasegray] (0,1.25)--(6.15,1.25) node[right] {$s$};
 \fill[phaseblue!10] (0.65,0.22) rectangle (1.55,2.95);
 \fill[phasegreen!10] (4.3,0.22) rectangle (5.2,2.95);
 \draw[phasegray,densely dashed] (1.1,0.2)--(1.1,3.03) (4.75,0.2)--(4.75,3.03);
 \draw[phasegreen,thick,domain=0.7:5.9,samples=80] plot (\x,{1.25+0.022*(\x-4.75)^3});
 \foreach \x in {0.96,1.25}{\fill[phaseblue] (\x,1.25) circle(2.0pt);}
 \foreach \x in {4.38,4.52,4.66,4.80,4.94,5.08}{\fill[phasegreen] (\x,1.25) circle(1.5pt);}
 \node[phaseblue] at (1.1,3.13) {$I$: two terms};
 \node[phasegreen] at (4.75,3.13) {$J$: six terms};
 \node[above] at (1.1,1.35) {$+\quad-$};
 \node[phasegreen,anchor=west] at (2.4,1.92) {$F(s)\sim (s-v)^3$ near $v$};
 \draw[<->] (1.1,0.05)--(4.75,0.05) node[midway,below] {$k\delta$};
 \node at (3.0,-0.65) {(a) Suppress the six terms to third order};
\end{scope}
\begin{scope}[shift={(7.0,0)}]
 \draw[->,phasegray] (0,1.53)--(5.35,1.53) node[right] {$a$};
 \draw[->,phasegray] (2.5,0)--(2.5,3.3) node[above] {$b'$};
 \foreach \x in {0.4,0.8,...,4.8}{\foreach \y in {0.25,0.65,...,3.05}{\fill[phasegray!45] (\x,\y) circle(0.8pt);}}
 \begin{scope}[shift={(2.5,1.53)},rotate=26]
  \fill[phasegreen!14] (-2.35,-0.10) rectangle (2.35,0.10);
  \draw[phasegreen,thick] (-2.35,-0.10) rectangle (2.35,0.10);
  \draw[phasegreen,dashed] (-2.35,0)--(2.35,0);
 \end{scope}
 \node[anchor=west,phasegreen] at (2.6,0.6) {$b'=r_*a$};
 \draw[->,phasegreen] (3.6,0.82)--(3.15,1.79);
 \node[align=center] at (2.6,-0.50) {(b) $|a|\ll L/k^2$,\quad $|b'-r_*a|\ll E_0$};
\end{scope}
\end{tikzpicture}
\caption{The two groups in the mixed $2+6$ moment and the resulting integer strip. The left panel depicts the cubic behavior at $v$; the actual test is $F(s)=(s-v)^3/(s-c)^2$. The right panel is a schematic in the $(a,b')$ lattice, not a claim about the actual number of points on any one strip. Its central slope is independent of the physical freezing cell.}\label{circle:fig:triple-zero}
\end{figure}

\medskip\noindent\emph{Step 4: averaging over the strips.}
For fixed signed index difference of the two children, the $r_*$
form a translated grid of spacing \(\asymp d_0\delta\) across all
parents. In particular, it is possible to average the integer
condition in \eqref{circle:eq:triple-strip} before optimizing over parent
coefficients.

Set the three cutoffs \(k_{j,*}=C Y^{u_j}\), where
\[
 (u_1,u_2,u_3)=(11/144,1/36,0)
\]
and \(C\) is a sufficiently large constant. For a far pair
\(k>k_{j,*}\) we have \(E_0\ll1\): the smallest of
\(a_j+2u_j\) is \(23/72\), \(2a_j\ge1/3\), and
\(W Y^{-23/72}\le W^{-7/108}\).
The term \(a=0\) contributes \(O(1)\) choices. For each
\(1\le|a|\ll A_0\) there are \(O(1+d_0|a|)\) possible integers
\(b'\) as \(r_*\) ranges over the macrointerval. For fixed \(b'\)
the fraction of grid positions in the strip is
\(O(\delta+E_0/(d_0|a|))\), by dividing its length by the grid spacing
and adding one endpoint. The point of averaging is that a particular narrow strip can contain many lattice points if its slope happens to be arithmetically special. Rather than assert a uniform area estimate for every strip, we sum over its grid of slopes. For $a\ne0$, multiplication of the number of possible $b'$ by the fraction of admissible grid positions gives the bound
\[
 \sum_{1\le |a|\ll A_0}(1+d_0|a|)
       \left(\delta+\frac{E_0}{d_0|a|}\right)
 \ll \delta A_0+d_0\delta A_0^2
       +\frac{E_0}{d_0}\log(2+A_0)+E_0A_0 .
\]
Adding the $a=0$ contribution, substituting $A_0,E_0$ from \eqref{circle:eq:triple-strip}, and using $d_0 L^2\asymp W^2$ and $M_j=W^2\delta$, the average number of differences is at most
\begin{equation}\label{circle:eq:mean-strips}
 T^\epsilon\bigl(1+L\delta/k^2+L\delta^2+M_j/k^4+
                         M_j\delta/k^2\bigr).
\end{equation}
The normalization counts all grid positions, including empty caps.

We now put this arithmetic estimate back into the mixed moment. For a fixed vertical point $y$, write $x=(\alpha,\omega)$ in the original integer-character coordinates (or pull the skew period lattice back to these coordinates), and expand the horizontal Fourier series
\[
 |S_I(x,y)|^2=\sum_{\mathbf d\in\mathbb Z^2}A_{I,\mathbf d}(y)e(\mathbf d\cdot x),
 \qquad |S_J(x,y)|^6=\sum_{\mathbf d\in\mathbb Z^2}C_{J,\mathbf d}(y)e(\mathbf d\cdot x).
\]
The horizontal integral pairs $A_{I,\mathbf d}$ with $C_{J,-\mathbf d}$. After integration against the vertical weight, all differences outside \eqref{circle:eq:triple-strip} have zero contribution, by the four constraints proved above. It is only at this point that we take absolute values of the surviving Fourier coefficients. For each retained horizontal difference the coefficient of
\(|S_I|^2\) has modulus \(O(M_j)\), since specifying one endpoint
determines the other. The modulus of the complementary horizontal
coefficient of \(|S_J|^6\) is at most its horizontal mean.
Equation \eqref{circle:eq:child-six} bounds its weighted vertical integral.
Thus the cost per difference is \(O_\epsilon(T^\epsilon M_j^4R_0^2)\).
In this argument all tuples with an impermissible difference were
removed from the integral by Fourier support before estimating the
remaining coefficients in absolute value.

\medskip\noindent\emph{Step 5: the far--near recursion.}
At a given angular scale the strip count is useful for separated children, but it would be wasteful to apply it when their separation is comparable to their widths. We retain the near pairs as single-cap eighth moments and let a finer scale deal with them. This gives a recursion for the positive moments, rather than treating the two classes by independent worst-case bounds.

For each level let
\[
 Z_j=W^{-8}\delta_{j-1}^{-3}
 \sum_{|P|=\delta_{j-1}}\sup_{|c_{\ell h}|\le1}\fint |S_P|^8 ,
\]
with the bounded macrorectangle enlargements of the preceding
localization argument. Write \(B=B_j\), \(k_*=k_{j,*}\).
At dyadic distances \(k<|i-i'|\le2k\) there are \(O(k)\) choices
of signed grid displacement. This range therefore has relative
weight \(O(k/B)\) among all pairs. The normalization of the point
count is
\[
 W^{-8}\delta_{j-1}^{-3}B^2(\delta_{j-1}^{-1}B^2)M_j^4=1.
\]
Indeed, there are $O(\delta_{j-1}^{-1})$ parents and $O(B^2)$ ordered child pairs per parent. The factor $M_j^4$ is the cost per horizontal difference and $B^2$ is the eighth-power coefficient of the cubic cone
estimate \cite[Theorem~5.3]{GMO}, and the parent and child pairs
account for the term in parentheses. Sum \eqref{circle:eq:mean-strips} with
weight \(k/B\) for \(k>k_*\). The two area terms cost
\(O(M_j/(Bk_*^3)+M_j\delta/(Bk_*))\), and \(k_*^2\delta\ll1\)
absorbs the latter. The endpoint errors \(L\delta^2+L\delta/(Bk_*)\)
are \(O(t)\) using \eqref{circle:eq:three-grids} and \(Y\ge W^{10/3}\).
For \(k\le k_*\), use \(|S_I|^4|S_J|^4\le
(|S_I|^8+|S_J|^8)/2\). A child has \(O(k_*)\) partners. These
positive single-cap integrals reassemble across physical cells with
the same static Fourier modes, before the supremum in \(Z_{j+1}\)
is taken. As \(\delta_{j-1}^{-3}B^3=\delta_j^{-3}\), we have proved
\begin{equation}\label{circle:eq:eight-recurrence}
 Z_j\ll_\epsilon T^\epsilon
 \bigl(R_0^2(1+t+M_j/(Bk_*^3))+(k_*/B)Z_{j+1}\bigr).
\end{equation}
Finally \(\|S_I\|_\infty\ll M_3\) on a last cap. Multiplying
\eqref{circle:eq:child-six} by \(M_3^2\) and summing over the
\(O(\delta_3^{-1})\) last caps gives \(Z_4\ll_\epsilon
T^\epsilon M_3 R_0^2\).

\medskip\noindent\emph{Step 6: balancing the three scales.}
The recursion \eqref{circle:eq:eight-recurrence} isolates two opposing costs. Taking a larger separation threshold decreases the far-pair strip-counting term, but increases the coefficient of the next-level moment. To see the choice of cutoffs, put $e_4=a_3$. If the next level
costs \(W^2Y^{-e_{j+1}}\), the two nonconstant costs in
\eqref{circle:eq:eight-recurrence} have exponents of decay in \(Y\)
given by \(2a_j-a_{j-1}+3u_j\) and
\(e_{j+1}+a_j-a_{j-1}-u_j\). Equating these exponents gives
\[
 u_j=\frac{e_{j+1}-a_j}{4},\qquad
 e_j=2a_j-a_{j-1}+3u_j.
\]
Starting from the terminal bound $e_4=a_3=1/3$ yields the following values, in the order in which the recursion is evaluated:
\[
\begin{array}{c|cccc}
 j & a_{j-1}&a_j &u_j&e_j\\\hline
 3&5/18&1/3&0&7/18\\
 2&1/6&5/18&1/36&17/36\\
 1&0&1/6&11/144&9/16
\end{array}
\]
Thus the power $9/16$ comes from the cubic vanishing estimate for the separated pairs and the re-use of the moment estimate at the finer scale for the near pairs. The scale gains are not independent numerical optimizations.
The three choices obey \(1\ll k_*\ll B\) up to fixed endpoint
constants. With \(\kappa\) small enough in terms of \(\epsilon\),
we conclude that \(Z_1\ll_\epsilon T^\epsilon
R_0^2(1+t+W^2Y^{-9/16})\). Taking eighth roots and adding back
the large-ray ranges proves \eqref{circle:eq:static-eight}.
\end{proof}

\section{The stronger bound: combining the spacing estimates}\label{circle:sec:global}

\begin{proof}[Proof of Theorem~\ref{circle:thm:circle}]
Write \(\beta=295/949\), \(p=\log_T\rho\), \(\tau=1-p\), \(m=\log_T M\), \(h=m-\tau\), and \(s=7\beta/2-1\). It suffices to treat \(m\le1/2,\ \tau\ge\beta\). Integer roundings of the power-scale lengths below affect only fixed factors. Small perturbations of the exponents will be denoted by \(\eta>0\), chosen sufficiently small in terms of \(\epsilon\).

To specify precisely the analytic input to the optimization, let \(D_q\) denote the common upper bound for the normalized complete-prefix norms \(\|(F_\mu)^*\|_{L^q_\#}/\sqrt{KL}\), including the finitely many derivative indices in the sampling inequality. By \eqref{circle:eq:static-reduction}, \eqref{circle:eq:static-eight} and \eqref{circle:eq:static-twelve}, the bounds required below are
\begin{align}
 D_{12}&\ll_\epsilon T^\epsilon t(1+W^2Y^{-1/3})^{1/4}
 &&(Y\gtrsim W^4),\label{circle:eq:input12}\\
 D_8&\ll_\epsilon T^\epsilon t(1+W^2Y^{-1/2})^{1/4}
             (1+W^2Y^{-9/16})^{1/8}
 &&(W^{10/3}\lesssim Y\lesssim W^{51/10}).\label{circle:eq:input8}
\end{align}
These inequalities follow from Propositions~\ref{circle:prop:static-spacing} and~\ref{circle:prop:static-eight} and \eqref{circle:eq:static-reduction}, including the endpoint and derivative terms. For a block \(Q=tR\) the sampling inequality \eqref{circle:eq:sampling}, after division by \(H\), gives
\begin{equation}\label{circle:eq:factorraw}
 \frac{R^2\sqrt{KL}}{HQ}\, P^{1/q} n_Q^{1-2/q}B_Q^{1/q}D_q,\qquad
 P\asymp H^4N^2Q^2/R^8 .
\end{equation}
Additionally the transformation errors contribute \(O_\epsilon(T^\epsilon M/\sqrt{HN})\). At the balanced length of \eqref{circle:eq:deepBQ}, \(P/(n_0t^2)\asymp W^2\). With \eqref{circle:eq:deepBQ}, the factor preceding \(D_q\) in \eqref{circle:eq:factorraw} is at most
\[
 \frac{M}{\sqrt{HN}}W^{2/q}t^{-2+8/q}.
\]
With \(B_Q\ll T^\epsilon\mathfrak b\) it is at most \(T^\epsilon M(HN)^{-1/2}W^{4/(3q)}t^{-2+20/(3q)}\). When using \eqref{circle:eq:wattext}, multiply the latter expression by the \(1/q\) power of the parenthesis there. For both \(q=8,12\) these powers of \(t\) absorb the factor \(t\) in \eqref{circle:eq:input12} and \eqref{circle:eq:input8}. Summing over \(Q\) costs a logarithm.

Put
\[
 p_a=\frac{1251}{2000},\quad p_l=\frac{37}{58},\quad
 p_x=\frac{641}{1000},\quad p_s=\frac{659}{1000},\quad
 p_m=\frac23,\quad p_r=\frac{640}{949}.
\]
If \(h\le s\) or \(p\le p_a\), the two classical inequalities of \cite[(2.2)]{CGZZ} apply: \(2(1+s)/7=\beta\), \((13p_a+3/2)/31<\beta\), and \(M^2/(HT)\le1\). For \(h\ge s,\ p_a\le p\le p_l\), use the argument of \cite[\S\S3--4]{CGZZ} with \(x=(11p+1)/15+\eta\) and \(J=\lceil T^x/M\rceil\). We record the checks since this differs from their fixed value of \(MJ\). With \(U=\rho/M\), their quantities \(a,b\) in (4.1) are \(\rho^5/(MJ)^6,\ \rho^4/(MJ)^5\). Substitution into (3.11) and (4.2) bounds the powers required to be negative by
\[
 \tfrac12-x,\ 5p-6x,\ \tfrac52-4p,\ 4p-5x,\ p+2-5x,\ 
 5p-4x-1-s,\ 9p-1-9x,\ 6p+\tfrac32-10x,\ 7x-6p.
\]
At \(\eta=0\) their respective maxima at \(p_a,p_l\) are \(-1/1500,-1/58\). The remaining requirement is \(11p+1-15x\le0\). Affinity and a sufficiently small positive \(\eta\) give power margins throughout. In particular \(J/U\ll1\), \(\rho(J/U)^7\ll1\), \(\rho(J/U)^6\gg1\), and \(\rho/U^5=o(1)\). The bounds in (4.2) needed below are
\[
 a,\ UJ^{-5},\ Jb,\ HJb^2,\ \rho b^2/U^3,\ \rho b/(HU^3)=o(1),
 \qquad H\rho b^3/U^3\ll1 .
\]
Here \(H/U=M^2/T\le1\), including \(M\asymp \sqrt T\). The diagonal part (4.5) is admissible since \(HUb^3=aHJb^2\). In their nonzero-integer branch let \(r_1\) be a dyadic value of the relative dual difference, \(U^4/\rho\ll r_1\ll a\). Then \(b/r_1\ll \rho b/U^4=UJ^{-5}=o(1)\), as required in the inversion (4.7). Put \(K_1=Ur_1,\ Z_1=\rho r_1/U^4,\ D_1=Hb^2/r_1\), and take \(Q_1=\lfloor c\rho b r_1/U^3\rfloor\) with \(c\) a suitably small absolute constant. If \(Q_1<2\), (4.9) gives \(B_{r_1}/(HU)\ll 1+H\rho b^3/U^3\). Otherwise \(Q_1D_1\ll cH\rho b^3/U^3\), and \(Q_1/(Hr_1)\ll\rho b/(HU^3)=o(1)\) with a power saving. Thus the Fourier cutoff, derivative ranges and stationary-phase errors of (4.11)--(4.17) remain valid. In particular \(Hr_1\) grows by a power of \(T\) on these nonempty ranges. The remaining terms in (4.18) are \(Q_1/\sqrt{Z_1K_1}\ll(\rho b^2/U^3)^{1/2}\) and \((Q_1/(Hr_1))^{1/2}\); hence \(B\ll_\epsilon T^\epsilon HU\). Formula (3.4) gives exponents \((1+8p+6x)/30\le9/29+O(\eta)\) and \(x-p/2<\beta\). The balance making \(H\rho b^3/U^3\ll1\) is exactly \(15x\ge11p+1\).

For \(p\ge p_l,\ h\ge s\) set
\begin{equation}\label{circle:eq:globalvars}
 \begin{gathered}
 a=(8p-5)/35,\qquad z_i=(5-22p)/35,\qquad w_i=3a,\\
 y_i=(10-9p)/35,\qquad A_i=(10-p)/30,\qquad D=5-p-10m .
 \end{gathered}
\end{equation}
Here \(D\) measures the length transition \(HM^9=T^4\). If \(N\asymp N_{\rm I}T^d\), the exponents of \(N,W,Y\) are
\[
 n=m+z_i+d,\qquad w=w_i+d/2,\qquad y=y_i+2d.
\]
The exponents of \(N_{\rm II}/N_{\rm I}\) and \(N_{\rm III}/N_{\rm I}\) are respectively \(3D/35\) and \(a-D/15\). The standard length is \(N_{\rm I}\) if \(D\le0\), and \(\min(N_{\rm II},N_{\rm III})\) otherwise.

We first dispose of the branch on which the standard length is \(N_{\rm III}\). The first term of \cite[(5.4)]{CGZZ} then has exponent \(c=(14-4p-7m)/27\). Its companion in the separate fourth-power term has exponent \(3c/2-\tau/2\), so both suffice whenever \(c\le\beta\). For a second bound, apply the \(B\)-process to the exponent pair \((771/8116,1499/2029)\) of \cite[p.~285]{Sargos}, obtaining, to an arbitrarily small loss,
\[
 (k,\ell)=(969/4058,4829/8116).
\]
The derivative of the shifted reciprocal phase has size \(\asymp \rho/M\), which grows by a power here, and its higher derivatives have the monomial asymptotics verified in \cite[proof of Proposition~2.2]{CGZZ}. Hence \(kp+(\ell-k)m\) is admissible uniformly on the original subintervals. At its intersection with \(c\), the common exponent is \([14(\ell-k)+(11k-4\ell)p]/[7+27(\ell-k)]\). Since \(11k>4\ell\) and \(p\le1-\beta\), the bound follows from
\[
 \beta>\frac{10\ell-3k}{7+23\ell-16k}=\frac{6068}{19553}.
\]
In the other two standard branches \(c\le A_i\) for the first term in (5.4), by (5.5) there. Thus for \(p\ge p_r\) both terms suffice, since \(A_i\le\beta\).

For completeness, the hypotheses for these uses of the standard length extend to \(\tau\in[\beta,1-p_l]\). In the computations of \cite[(5.6) and the two displays flanking it]{CGZZ}, use \(m\ge\tau+s\). The least of the three exponents of \(N\) is bounded below by the minimum of
\[
 \tau+s+(22\tau-17)/35,\quad (6\tau+s-1)/7,\quad(6\tau+5s-2)/3.
\]
The upper bounds for the powers of \(H/R^2,H/N,R/H,N/M,HN^3T/M^4,H^2N^3/(MR^4)\), in that order, are maxima of the following pairs:
\[
\begin{gathered}
 ((8-33\tau)/70,(1-3\tau-s)/3),\quad
 ((17-57\tau)/35,(2-6\tau-2s)/3),\\
 (3(8\tau-3)/35,(3\tau-2s-1)/6),\quad
 ((22\tau-17)/35,(-\tau-6s-1)/7),\\
 ((31\tau-16)/35,(\tau-1)/5),\quad
 ((8\tau-3)/7,(8\tau-3)/16).
\end{gathered}
\]
At \(\tau=\beta,1-p_l\), the respective lower bounds are \(193/1898,69375/385294\), and the largest upper bounds are \(-1/146,-3/464\). This verifies Watt's size conditions at the standard length independently of the original choice of \(\beta\).

On \([p_x,p_s]\) and \([p_s,p_m]\) keep the standard length and apply respectively \eqref{circle:eq:input12} and \eqref{circle:eq:input8}. The bounds at \(d=0\) are
\begin{align*}
 A_i-w_i/9+(2w_i-y_i/3)_+/4,\qquad
 A_i-w_i/18+G(w_i,y_i),\\
 G(w,y)=(2w-y/2)_+/4+(2w-9y/16)_+/8,\qquad u_+=\max(u,0).
\end{align*}
At \(d\ge0\) the affine parts decrease by \(4d/9,5d/12\), respectively. The correction in the first expression increases by at most \(d/12\), and \(G\) is nonincreasing in \(d\). The ratio \(y/w=4+(2-3p)/w\) moves towards 4. At \(d=0\), \(y>4w\) throughout the first interval, and \(4\le y/w<5\) throughout the second; these conditions persist. The two endpoint values of the first expression are \(65257/210000,130513/420000\), and those of the second are \(4341/14000,13/42\). All four are \(<777/2500<\beta\); convexity in \(p\) gives the interior. Also \(K_0=N/R=Y/W\gg W^2\) in these ranges.

It remains to choose \(N\) on \([p_l,p_x]\) and \([p_m,p_r]\) when the standard length is not \(N_{\rm III}\). Those branches satisfy
\[
 -p\le D\le 105a/16+O(1/\log T).
\]
For \(D\le0\) take \(d=a\), so \(N\asymp M\rho^{-2/5}\), \(y=p/5\), \(w=4p/5-1/2\), and \(X_0\ll Y\). Use \eqref{circle:eq:deepBQ}. For \(D\ge0\) take \(d=a-D/15-\eta\), so that \(N\ll N_{\rm III}\); use \eqref{circle:eq:wattext}. Transformations and the latter spacing estimate require, with \(r=(3m-n-1)/2\),
\begin{equation}\label{circle:eq:sizegeom}
 n>1/10,\quad 0<r<h<n<m,\quad 2r>h,\quad
 h+3n+1<4m,\quad n-r>2w .
\end{equation}
On \(D\ge0\) we need in addition \(2h+3n\le m+4r\).
Here and below all checks involving \(\eta\) may first be made at \(\eta=0\). On each of the two \(p\)-intervals the affine inequalities in \eqref{circle:eq:sizegeom} take their minimum at an endpoint \(p\) and one of \(D=-p,0,105a/16\). Substituting \(m=(5-p-D)/10,\ d=a-D_+/15\) at these vertices gives
\[
 \min\{n-1/10,r,h-r,n-h,m-n,2r-h,4m-h-3n-1,n-r-2w\}\ge 9/928>1/200 .
\]
For the additional inequality, \(m+4r-2h-3n=D/3\) on \(D\ge0\) at these choices of length before perturbation; decreasing \(d\) by \(\eta\) gains \(5\eta\) in this inequality. Up to \(O(\eta)\) we have \(d\ge3D/35\) on this branch. These facts ensure that the losses due to integer endpoints and the fixed constants in Watt's hypotheses are harmless.

On \([p_l,p_x]\), \(y>6w\) at all these vertices, hence everywhere by affinity. The twelve-moment factor in \eqref{circle:eq:input12} costs only \(T^\epsilon t\). For \(D\le0\) and \(D\ge0\) the resulting exponents are respectively
\[
 m-(h+n)/2+w/6,\qquad
 A_i-w_i/9-4d/9+(7/36)(d-3D/35)+O(\eta).
\]
Both equal \(5/12-p/6+O(\eta)\le 9/29+O(\eta)\).

On \([p_m,p_r]\) the same vertex test on linear inequalities yields \(3796/1125\le y/w\le4\), strictly inside the eighth-moment range. For \(D\le0\) the eight-moment exponent is
\begin{equation}\label{circle:eq:deep8}
 E=m-(h+n)/2+w/4+G(w,y).
\end{equation}
It is independent of \(m\). For \(D\ge0\) it is
\begin{equation}\label{circle:eq:shal8}
 A_i-w_i/18-5d/12+(7/24)(d-3D/35)+G(w_i+d/2,y_i+2d)+O(\eta).
\end{equation}
At \(D=0\) this agrees with \eqref{circle:eq:deep8} up to \(O(\eta)\). With \(\eta=0\), the affine part in \eqref{circle:eq:shal8} has slope \(-1/60\) in \(D\). The first positive part in \(G\) is constant in \(D\), and the second has slope at most \(1/960\), so its maximum occurs at \(D=0\). At \(p=p_m\), \eqref{circle:eq:deep8} equals \(37/120<\beta\). Near the right endpoint \(p\ge80/119\) both positive parts are active, since their arguments are \(3p/2-1\) and \(119p/80-1\). Inserting them gives \(E=59p/128\). The increasing first-spacing bound and the previously decreasing bound \(A_i\) meet when
\[
 \frac{59p}{128}=\frac{10-p}{30},\qquad p=\frac{640}{949},\qquad E=\frac{295}{949}.
\]
Convexity of \eqref{circle:eq:deep8} gives the same upper bound on the whole interval. The error \(M/\sqrt{HN}\) is dominated by the displayed main bounds before the exponent optimization. Finally absorb \(O(\eta)\) and all logarithmic factors into \(\epsilon\). The common reduction in Section~\ref{circle:sec:overview}, with Fourier cutoff \(\lfloor MT^{-\beta}\rfloor\) for \(M\ge2T^\beta\), now yields both discrepancy bounds from \eqref{circle:eq:input12}--\eqref{circle:eq:input8}, with $T=X$ for the circle and $T=4X$ for the divisor error.
\end{proof}

\section{Algebraic rigidity and the question of iteration}\label{circle:sec:outlook}
A finer analysis of the radial rows and a more
elaborate use of the algebraic structure already
present in the argument may lead to a marginal
improvement in the exponent. We do not pursue
this refinement here, as it would substantially
lengthen the paper without, in the author's view,
introducing a substantially new idea.

The author is more interested in identifying
new algebraic structures that can be exploited
to obtain further cancellation.

The third transformation has exposed relations not conveniently available after the first two. This raises a tempting question: can the process continue? The preceding argument contains two different sorts of iteration. The first is a fixed sequence of phase transformations, each of which changes which arithmetic information is visible. The second is the three-scale recursion in the eighth moment, which reduces nearby angular interactions to finer ones while estimating separated interactions by integer-strip counts. The latter is a proved component of the argument; a sequence of further phase transformations that yields successive improvements is a different, open problem.

A simple model isolates the algebraic part of the question. Suppose that on an interval away from the zeros of a fixed polynomial \(Q\), a frequency map provides the linear space
\[
 \mathcal V_d=\{P(s)/Q(s):\deg P\le d\}.
\]
For a signed frequency functional \(\mathcal D\) supported on two angular intervals of width \(\delta\), suppose its action on a controlled basis of \(\mathcal V_d\) is \(O(\delta^d)\). Taking \(F_v(s)=(s-v)^d/Q(s)\), with \(v\) the center of one interval, makes that interval's contribution \(O(\delta^d)\) provided the number and weights of the points are bounded. At distance \(k\delta\), on a nondegenerate subinterval where \(|F'_v|\asymp(k\delta)^{d-1}\), a two-point signed difference may then yield an angular tolerance of order \(\delta/k^{d-1}\), after accounting for the radial difference and the signed Taylor remainder. In the cubic case the argument of Section~\ref{circle:sec:eight} supplies precisely these additional controls and removes the dependence of the strip's slope on the freezing cell. For larger \(d\) the corresponding controls do not follow just from dimension counting.

This suggests asking whether a further transformation can produce a phase family with more usable exact arithmetic characters and a higher-order finite-dimensional normal form, while preserving control of the sampling set. A successful iterative scheme would need, at each step, (i) a uniform transformation with all boundary and amplitude errors controlled, (ii) an anisotropic finite-window estimate retaining the exact integer constraints, (iii) a quantitative count of the surviving resonances, including repeated rays, and (iv) a choice of lengths for which the second-spacing cost does not erase the gain. One would then need a uniform improvement rule for the resulting exponent, not merely a formal increase of dimension or moment order.

There is no automatic improvement from applying the \(B\)-process again: in a single nondegenerate variable, the Legendre transform is involutive up to the usual sign conventions. New information must come from the additional parameters, arithmetic coding, or a genuinely finer localization. Nor do the gains in the present three-scale recursion establish convergence toward \(1/4\). A general iteration would require a stable class of transformed phases and quantitative uniform bounds, which are not established here. Nevertheless, the combination of rational decomposition, higher-order geometry and algebraic cancellation offers a concrete direction for extending the classical method. The Farey dissection is not a theorem about what every eventual proof must do, but it has repeatedly revealed the arithmetic structure behind cancellation. It may well be one of the pieces of a proof at the conjectural scale $1/4$. The question is how much of that structure still remains hidden.

\section{A split distribution estimate for first spacing}\label{circle:sec:split-distribution}

There are two complementary refinements of the quadratic-cone first-spacing
problem. The earlier note \cite{Hu} separates the radial and transverse
contributions to the local square-function energy. Cen--Gao--Zhang--Zhang
\cite[Section~6 and Appendix~B]{CGZZ} instead preserve distinct distributional
contributions through the double large sieve. These refinements can be combined:
the radial energy has its own amplitude cutoff, whereas the diagonal energy
retains the sixth-power distribution bound of \cite{CGZZ}. This yields a
refinement of the first-spacing estimate itself, independently of any further
optimization of the discrepancy exponent.

\begin{proposition}\label{circle:prop:split-distribution}
Suppose that $1\le L<K\le\eta^{-1}\le KL$. Set $P_0=KL$ and
$Z=\eta K^2$. For $|a_{kl}|\le1$, let
\[
 F_a(x)=\sum_{k\sim K,\,l\sim L}a_{kl}
 e(lx_1+klx_2+l\sqrt{k}\,x_3),\qquad
 \mathcal B_\eta=[-1,1]^2\times
 \left[-\frac{1}{\eta L\sqrt K},\frac{1}{\eta L\sqrt K}\right].
\]
Define
\[
 \mathcal D_\eta(\lambda)=\sup_{|a_{kl}|\le1}
 \frac{|\{x\in\mathcal B_\eta:|F_a(x)|>\lambda\}|}{|\mathcal B_\eta|}.
\]
For each $\epsilon>0$, there exists a constant $C_\epsilon$ such that, writing
$\Lambda_R=C_\epsilon P_0^{\epsilon}P_0Z^{-1/4}$, we have
\begin{equation}\label{circle:eq:split-cone-distribution}
 \mathcal D_\eta(\lambda)\ll_\epsilon P_0^\epsilon
 \left(\frac{P_0^3}{\lambda^6}
 +\frac{KZL^2}{\lambda^4}
 +\frac{KL^3}{\lambda^4}\mathbf1_{\{\lambda\le\Lambda_R\}}\right).
\end{equation}
In particular, for each fixed $4<q<6$,
\begin{equation}\label{circle:eq:split-cone-moment}
 \sup_{|a_{kl}|\le1}\|F_a\|_{L^q_\#(\mathcal B_\eta)}^q
 \ll_{q,\epsilon}P_0^\epsilon
 \left(P_0^{q/2}+KZL^2P_0^{q-4}
 +KL^3(P_0Z^{-1/4})^{q-4}\right),
\end{equation}
where the norm is normalized by the measure of the box.
\end{proposition}

\begin{proof}
We may assume $K>4$, since otherwise $L$ and $K$ are bounded and the
trivial amplitude estimate suffices.
We use the cutoff $\chi$, normalization volume $V$, projected summands
$u_{\theta,kl}$ (with the coefficients $a_{kl}$ included in the
pair terms), coarse sectors $\vartheta\in\mathcal P_\Delta$, and
nonnegative convolution kernels $\psi_\vartheta$ from
\cite[Section~6]{CGZZ}. In particular,
$\Delta\asymp K\sigma$, $\sqrt Z\lesssim\Delta\lesssim K$, and
$\#\mathcal P_\Delta\lesssim K/\Delta$. With $f=\chi F_a$, their
(6.3)--(6.5) imply, for every $\delta>0$,
\[
 \lambda^4\frac{|\{x\in\mathcal B_\eta:|F_a(x)|>\lambda\}|}
 {|\mathcal B_\eta|}
 \ll_\delta P_0^\delta V^{-1}
 \sum_{\Delta,\vartheta}\int_{\{T_\vartheta\ge u\}}T_\vartheta^2,
 \qquad u=c_\delta P_0^{-\delta}\lambda^2\Delta^2/K^2,
\]
where $T_\vartheta=\psi_\vartheta*\sum_{\theta\subseteq\vartheta}|f_\theta|^2$.
The fixed radial subdivisions in that construction are harmless.

Expand $T_\vartheta=J_\vartheta+R_\vartheta+C_\vartheta$, grouping terms
according to $(k,l)=(k',l')$, $k=k'$ and $l\ne l'$, and $k\ne k'$,
respectively, in the expansion of $|f_\theta|^2$ before convolution.
These three quantities are real, but the latter two need not be nonnegative.
The elementary inequality
\[
 T_\vartheta^2\mathbf1_{\{T_\vartheta\ge u\}}
 \le9\sum_{X\in\{J_\vartheta,R_\vartheta,C_\vartheta\}}
 |X|^2\mathbf1_{\{|X|\ge u/3\}}
\]
follows by choosing a summand of largest absolute value. Thus the three
contributions may be estimated separately.

Write $w=Z/\Delta$ and $v=LZ/\Delta^2$, and let
$E_X(\Delta)=V^{-1}\sum_{\vartheta\in\mathcal P_\Delta}\|X_\vartheta\|_2^2$
for $X=J,R,C$. We claim that
\begin{equation}\label{circle:eq:split-cone-energies}
 E_J(\Delta)\ll K\Delta L^2,\qquad
 E_R(\Delta)\ll KL^2v,\qquad
 E_C(\Delta)\ll_\delta P_0^\delta K\Delta wL(1+v).
\end{equation}
Indeed, (6.8) of \cite{CGZZ} gives $|k-k'|\lesssim w$ and
$|l-l'|\lesssim v$ for every retained pair. Each frequency atom meets only
$O(1)$ finest sectors, and each product of two convolved pair terms has
integral $O(V)$ in absolute value, by the $L^4$ bounds used there.
Fourier support forces the exact relations (with one pair reversed when
necessary)
\[
 a=l_1'-l_1=-(l_2'-l_2),\qquad
 l_1d_1+l_2d_2=a(k_2'-k_1'),\qquad d_i=k_i'-k_i.
\]
All four angular indices lie in one interval of length $O(\Delta)$.
For the diagonal term there are $O(\Delta^2L^2)$ choices per sector.
For the radial term $d_1=d_2=0$ and $a\ne0$, so that $k_1'=k_2'$;
there are $O(\Delta L^2v)$ choices per sector (none when the allowed
nonzero difference range is empty). The restrictions on both pairs are
retained in this count.
For the transverse term both $d_i$ are nonzero; if the allowed nonzero
angular difference range is empty, this term is absent. Otherwise $w$
is bounded below by a positive absolute constant. Choose
$k_1',k_2',a,d_2,l_2$, in $O(\Delta^2(1+v)wL)$ ways.
For an admissible tuple the remaining product $l_1d_1$ is a specified
nonzero integer of size $O(KL)$. The divisor bound gives
$O_\delta(P_0^\delta)$ possibilities. All remaining indices are determined.
Multiplying by $O(K/\Delta)$ gives \eqref{circle:eq:split-cone-energies}.
The transverse count retains the two widths in (6.8), in the spirit of
\cite{Hu}, rather than discarding the radial difference restriction as in
\cite[Section~6.2]{CGZZ}. Here
$\Delta w(1+v)L=w^2L^2+\Delta wL$.

The elementary pointwise bounds from the same support restrictions give
\[
 \|J_\vartheta\|_\infty\ll\Delta L,\qquad
 \|R_\vartheta\|_\infty\ll\Delta Lv.
\]
For $J$, the threshold $|J_\vartheta|\ge u/3$ requires
$\Delta\ll_\delta P_0^\delta K^2L/\lambda^2$. Summing the geometric
series in \eqref{circle:eq:split-cone-energies} thus gives
$\sum E_J\ll_\delta P_0^\delta P_0^3/\lambda^2$ over the selected scales.
For $R$, the threshold requires
\[
 \lambda^2\ll_\delta P_0^\delta K^2L^2Z/\Delta^3
 \ll_\delta P_0^\delta P_0^2 Z^{-1/2}.
\]
Consequently the radial contribution vanishes above
$C_\delta P_0^{\delta/2}P_0 Z^{-1/4}$; at other amplitudes its total energy
is $O(KL^3)$, by the geometric sum of $v=LZ/\Delta^2$.
Finally, $w^2\lesssim Z$ and $\Delta w=Z$ imply
$E_C(\Delta)\ll_\delta P_0^\delta KZL^2$ for every scale.
There are $O(\log(2K))$ scales. Taking $\delta$ sufficiently small proves
\eqref{circle:eq:split-cone-distribution}, uniformly in the coefficients.

For \eqref{circle:eq:split-cone-moment}, use the layer-cake formula, the bound
$\mathcal D_\eta(\lambda)\le1$ for $\lambda\le\sqrt{P_0}$, and the
trivial amplitude bound $|F_a|\ll P_0$. Since $q<6$, the sixth-power
term integrated above $\sqrt{P_0}$ is $O_q(P_0^{q/2})$. Since $q>4$,
the transverse and radial terms are bounded by their respective upper
amplitude endpoints, $O(P_0)$ and $\Lambda_R$. Use smaller auxiliary
losses to absorb the power of $P_0^\epsilon$ in the latter endpoint.
\end{proof}

\begin{corollary}\label{circle:cor:split-distribution}
At $\eta=(KL)^{-1}$, for every fixed $4<q<6$,
\[
 \sup_{|a_{kl}|\le1}\|F_a\|_{L^q_\#(\mathcal B_\eta)}^q
 \ll_{q,\epsilon}(KL)^\epsilon
 \left((KL)^{q/2}+K^{q-2}L^{q-3}
 +K^{3q/4-2}L^{5q/4-2}\right).
\]
In particular, square-root order holds whenever
\[
 K^{q-4}\le L^{6-q},\qquad L^{3q-8}\le K^{8-q}.
\]
For example, $q=47/10$ is admissible throughout
$L^{61/33}\le K\le L^{13/7}$. For $L>1$, writing $K=L^r$, the largest
moment order permitted by these two conditions is
$(3+\sqrt{41})/2$, attained at $r=(1+\sqrt{41})/4$.
This extends the moment range of the earlier note; it is not asserted to be
the optimal square-root range for the discrete cone.
\end{corollary}
\begin{proof}
Substituting $Z=K/L$ into \eqref{circle:eq:split-cone-moment} gives the
three monomials displayed above. Dividing the latter two by $(KL)^{q/2}$
gives the respective ratios
\[
 \left(\frac{K^{q-4}}{L^{6-q}}\right)^{1/2},\qquad
 \left(\frac{L^{3q-8}}{K^{8-q}}\right)^{1/4}.
\]
For $K=L^r$ and $L>1$, the admissible interval is therefore
$(3q-8)/(8-q)\le r\le (6-q)/(q-4)$. This interval is nonempty precisely
when $q^2-3q-8\le0$ in the range $4<q<6$, which gives the stated endpoint
and the value of $r$ there.
\end{proof}

\subsection{The distributional large-sieve consequence}
In the notation of \cite[Lemma~B.1]{CGZZ}, put
$\mathfrak A=PB/n^2$, where $P$ is the box-volume factor in that lemma,
not $P_0$. If \eqref{circle:eq:split-cone-distribution} is the uniform distribution
input on the sampling box (also after integrating any additional physical
coordinate with uniformly bounded coefficients), then
\[
 \frac{|\mathcal S|}{n}\ll_\epsilon P_0^\epsilon
 \left[\mathfrak A^{1/6}P_0^{1/2}
 +(\mathfrak A KZL^2)^{1/4}
 +\min\{(\mathfrak A KL^3)^{1/4},P_0 Z^{-1/4}\}\right].
\]
Indeed, the normalized derivative sums used in the proof of
\cite[Lemma~B.1]{CGZZ} still have coefficients of modulus at most one.
For each such sum, the normalized integral of $|F|^2$ over $|F|>t$ is
bounded, by the tail-integral identity, by a constant times
\[
 P_0^\epsilon\left(P_0^3t^{-4}+KZL^2t^{-2}
       +KL^3t^{-2}\mathbf1_{\{t\le\Lambda_R\}}\right).
\]
Apply the cellwise estimate (B.3) of \cite{CGZZ} with this bound, and take
the truncation level $t$ to be a sufficiently large constant times
$P_0^\epsilon$ times the sum of the sixth-power and transverse thresholds
and the smaller of the ordinary radial threshold and $P_0 Z^{-1/4}$.
Here the auxiliary losses in the distribution estimate and in $\Lambda_R$
are first chosen smaller than $\epsilon$. If the smaller radial threshold
is the cutoff, choose $t>\Lambda_R$, so that the radial tail is absent;
otherwise its ordinary fourth-power bound suffices. The other two terms
are balanced as in (B.3). The diagonal sixth-power contribution is
unchanged. No improvement of that contribution, or of the final circle
and divisor exponents, is asserted here.

\end{document}